\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Raynaud's theta divisor of almost every genus-two curve of positive 2-rank over finite fields of characteristic two avoids all nonzero torsion supported at a fixed finite set of odd primes, after Ozman and Pries}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
Let $C$ be a genus-two curve in characteristic two, $J$ the Jacobian of its Frobenius twist, and $\Theta\subset J$ the theta divisor of Raynaud's bundle of locally exact differentials; a cyclic \'etale cover of odd degree has ordinary Prym when the corresponding torsion points avoid $\Theta$. On the geometric generic curve of each component of the strata of $2$-rank one and two, $\Theta$ contains no nonzero point of odd order, so every cyclic \'etale cover of odd degree has ordinary Prym; Ozman and Pries proved this for prime degrees, and on the ordinary stratum it also follows from a result of Nakajima. For every finite set $S$ of odd primes, a proportion tending to one of the finite-field fibres of a framed family on either stratum, and of any geometrically integral finite \'etale cover of its base, have no nonzero point of $\Theta$ whose order is supported at $S$, with no bound on the exponents. Over $\F_q$, all points of $\Theta$ whose order is supported at $S$ are rational over the extension whose degree is the least common multiple of the orders of Frobenius on $J[\ell]$, $\ell\in S$. On Moret-Bailly's supersingular pencil, a proportion tending to one of the parameters have positive primitive $2$-rank for every nontrivial cyclic cover of odd degree. Explicit curves have theta points of orders $7$, $13$, $15$ and $4159$, and one has none of prime order $\ell$ for any $\ell$ modulo which $2$ is a primitive root. We also determine the ordinary three-pole curves having a quintic cover with Prym of $2$-rank zero, and on the curve $z^2+z=x^3+ax+b/x$ of $2$-rank one, exactly one of the $156$ quintic covers has primitive $2$-rank zero if $ba^{16}=1$, and none otherwise.
\end{abstract}

\section{The finite-field and generic questions}
Let $C/k$ be smooth, projective and geometrically connected of genus two in characteristic two. Let $F:C\to X=C^{(1)}$ denote relative Frobenius and $J=\Pic^0(X)$. Raynaud's locally exact differential bundle $B$ \cite[\S1, especially (1)]{Raynaud} is the quotient of $F_*\mathcal O_C$ by $\mathcal O_X$. In an étale coordinate $t$, this quotient is freely generated by the class of $t$. Identifying that class with $dt$ identifies its square with $\omega_X$ (in a change of coordinate the square of the linear transition coefficient is the transition on differentials on the twist). Thus $B$ has degree one. Its theta support is the closed Abel curve
\[
 \Theta=\{L\in J:H^0(X,B\otimes L)\ne0\},\qquad
 i_B(R)=\mathcal O_X(R)\otimes B^{-1}.
\]
This description works without an effective rational representative of $B$. The $2$-rank $f$ is given by $\#J[2](\bar k)=2^f$. For a finite set $S$ of odd primes, $J\{S\}$ denotes points of finite order with all prime factors in $S$, including the origin. Ozman and Pries treat prime degree by degeneration and monodromy \cite[Thms.~1.1 and 8.3]{OP}. The ordinary geometric generic curve is also covered for arbitrary prime-to-characteristic cyclic degree by Nakajima's result, as recorded in \cite[\S1]{Yang}. The $2$-rank-one component and specializations with unbounded exponents are essential here.

\begin{theorem}\label{thm-theta-density}
Let $f\in\{1,2\}$. On the geometric generic curve of each component of $\mathcal M_2^f$, the only possible odd-order point of $\Theta$ is zero. Every connected étale cyclic cover of odd degree $n$ of this curve has ordinary Prym of dimension $n-1$.

Let $U/\F_q$ be a smooth geometrically integral open of the tricanonically framed stratum, or such an open in any of its geometric components descended to a finite field. For every finite set $S$ of odd primes,
\[
\lim_{m\to\infty}
\frac{\#\{u\in U(\F_{q^m}):\Theta_u(\bar{\F}_q)\cap
 (J_u\{S\}\setminus\{0\})=\varnothing\}}{\#U(\F_{q^m})}=1 .
\]
The same limit holds on every geometrically integral finite étale cover of $U$ and on every dense open of such a cover, over its finite field of definition. The exponents at the primes of $S$ are unbounded.
\end{theorem}

\begin{theorem}\label{thm-theta-field}
For any such curve over $\F_q$, of any $2$-rank, all points of $\Theta(\bar{\F}_q)\cap J\{S\}$ are already rational over $\F_{q^d}$, where $d$ is the least common multiple of the orders of Frobenius on $J[\ell]$, $\ell\in S$. A uniform choice is $\operatorname{lcm}_{\ell\in S}|\GL_4(\F_\ell)|$. Take $d=1$ if $S$ is empty.
\end{theorem}

The finite support in Theorem~\ref{thm-theta-density} is essential. For a curve over a finite field, the odd-order points of $\Theta$ are Zariski dense. This follows from Poonen's projection theorem \cite[Thm.~1.8]{PoonenMultiples}: for a generating irreducible locally closed subvariety of a semiabelian variety over $\overline{\F}_q$, projection onto the primary subgroup for a suitable density-one set of primes is surjective, and that set can contain any prescribed finite set. Every nonempty open of the translated Abel curve generates $J$. Apply the theorem to that open, requiring the set to contain $2$, and lift zero. The resulting point has zero two-primary component, hence odd order. Removing the origin first gives nonzero points. This known conclusion prescribes neither the order nor its odd prime support.

Two qualifications are necessary in comparing these questions with
\cite[Thm.~8.2(3), p.~473]{OP}. That result is quoted in \cite{OP} from
Pop and Sa\"idi \cite[Props.~2.1--2.3, pp.~112--114]{PopSaidi}, but it is
misquoted in two ways. First, the result of Pop and Sa\"idi constructs
orders coprime to any previously specified integer; its phrase ``pairwise
prime orders'' means pairwise coprime orders, and does not assert that the
orders themselves are prime. Second, the result of Pop and Sa\"idi is
formulated over $\overline{\F}_p$, and \cite{OP} omits that hypothesis.
The statement as quoted in \cite{OP}, with prime orders over an arbitrary
algebraically closed field, is false, as the following example shows. We
thank Rachel Pries for this formulation. The example
does not decide the corresponding prime-degree incidence question over
$\overline{\F}_2$.

\begin{example}[The base field in the prime-degree assertion]\label{ex-theta-prime-degree-correction}
There is a nonordinary genus-two curve over an algebraically closed field
of characteristic two for which every connected cyclic \emph{prime-degree}
\'etale cover of odd degree has ordinary Prym. Thus the statement quoted in \cite[Thm.~8.2(3)]{OP}, with prime orders
over an arbitrary algebraically closed base field, cannot hold.
\end{example}

The positive-rank conclusion fixes the prime support in advance. On the supersingular pencil of Theorem~\ref{thm-theta-pencil}, a different conclusion holds simultaneously at all odd conductors: the geometric primitive factor of every nontrivial odd cyclic cover has positive $2$-rank for a proportion tending to one of the finite-field parameters. At degree nineteen over $\F_4$ there are at least $274\,787\,348\,304$ such parameters. Theorem~\ref{thm-theta-quintic} also determines the ordinary three-pole locus admitting a cyclic quintic with $2$-rank-zero Prym.

\section{Proof overview}
On a genus-two Abel curve a nonzero difference occurs at most twice. Full monodromy places every primitive vector of a prescribed odd order in a single orbit. Three successive points of a translate of a cyclic subgroup cannot all occur when the entire translate lies on the curve. For a fixed finite field the corresponding small translation comes from powering Frobenius, the argument of Boxall's torsion lemma. For bounded torsion order the exceptional locus is a proper closed set. The remaining orders force a high divisibility of a Frobenius determinant. In a symplectic similitude coset the matrices where the determinant vanishes have measure zero, uniformly as the multiplier varies. Counting frames turns this estimate into density one. The counts of points on individual curves in the last section require neither a density theorem for rational primes nor a hypothesis on Hecke $L$-functions.

\section{Field of definition}
\begin{lemma}\label{lem-theta-differences}
For every nonzero $T\in J(\bar k)$, the intersection $\Theta\cap(\Theta+T)$ has at most two geometric points.
\end{lemma}
\begin{proof}
Write three distinct representations as $T=[R_i-S_i]$. The $R_i$ are mutually distinct, as are the $S_i$, since the Abel map is injective. For $i=2,3$ the divisors $R_1+S_i$ and $R_i+S_1$ are distinct and equivalent. Equality would force $R_1=S_1$. A moving effective divisor of degree two is canonical by Riemann--Roch. Both $S_i$ would therefore represent $K_X-R_1$, which has at most one effective representative: a degree-one function would make $X$ rational.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-theta-field}]
We give the prime-to-characteristic, mixed-order version of the powering argument in Boxall's lemma; compare \cite[Lemmas 2.4--2.5]{CorpetRef}. Write $A=\mathrm{Frob}_q^d$, so $A$ is the identity modulo each $\ell\in S$. On every $\ell$-primary component $z_\ell$ of a torsion point $z$, the orbit length of $A$ is a power of $\ell$: the successive kernels of reduction in $\GL_4(\Z/\ell^a)$ are $\ell$-groups. If $Az\ne z$, choose a moved component and raise $A$ to the product of the other orbit lengths. The resulting $U$ fixes those components and moves $z_\ell$. Let $(U-1)z_\ell=w$ have order $\ell^s$. Since $U-1$ is divisible by $\ell$ on the Tate module, the binomial expansion gives
\[
 (U^{\ell^{s-1}}-1)z_\ell=\ell^{s-1}w=:T\ne0.
\]
Indeed in the term with index $j\ge2$ the operator on $w$ is divisible by $\ell^{s-1-v_\ell(j)+j-1}$, hence by $\ell^s$ because $\ell$ is odd. The resulting power fixes $T\in J[\ell]$. If $z$ is on $\Theta$, its iterates give the whole orbit $z+jT$ ($0\le j<\ell$) on $\Theta$, and also on $\Theta+T$. This contradicts Lemma~\ref{lem-theta-differences}. Thus $Az=z$. Lagrange's theorem gives the uniform degree. Enumerating the rational points of $X$ and testing the orders of their images under $i_B$ now terminates.
\end{proof}

\section{Joint monodromy and specialization}
\begin{lemma}\label{lem-theta-monodromy}
For the geometric generic fibre of the tricanonically framed family on either positive $2$-rank stratum, the Galois image on $J[n]$ is $\Sp_4(\Z/n)$ for every odd $n$.
\end{lemma}
\begin{proof}
Achter--Pries \cite[Thm.~4.5, Lemma~5.2]{AP} give full prime-level monodromy. The full level-$\ell$ torsor is irreducible as in the proof of \cite[Prop.~4.3]{OP}; the bundle of tricanonical frames has geometrically integral fibres and is smooth. Passing to a nonempty smooth open of the framed base preserves irreducibility of the level cover. Thus the generic image surjects modulo $\ell$. This argument avoids assuming that an arbitrary singular integral base has its fundamental group generated at the generic point. Relative Frobenius has $2$-power degree and identifies the odd Tate modules up to symplectic similitude. The lifting theorem \cite[Thm.~1]{LSTX} gives full $\ell$-adic image.

For odd $\ell$, $G_\ell=\Sp_4(\Z/\ell^a)$ is perfect \cite[Prop.~1(b)]{LSTX}. The kernel of reduction modulo $\ell$ is an $\ell$-group. Its image in a nonabelian simple quotient is trivial. Such a quotient must therefore be $\operatorname{PSp}_4(\F_\ell)$, by simplicity \cite[Thm.~12.26]{Hall}. Its order $\ell^4(\ell^2-1)(\ell^4-1)/2$ strictly increases with $\ell$. If a subdirect product of two finite groups is proper, its two projections have a common nontrivial quotient: quotient each factor by those elements occurring with the other coordinate equal to $1$. A nontrivial finite quotient has a simple quotient. A simple quotient of a product of perfect groups factors through one factor since the factor images are commuting normal subgroups. Induction thus makes the simultaneous image the full product. The Chinese remainder theorem identifies that product with the group asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-theta-density}]
A primitive vector over $\Z/\ell^a$ can be completed to a symplectic basis: choose a vector pairing to $1$ and take the orthogonal complement of the resulting plane. The complement is a free symplectic summand. By Chinese remaindering and Lemma~\ref{lem-theta-monodromy}, all points of exact order $n$ are in one orbit. If the divisor contained one, it would contain all. For any $\ell\mid n$, the $\ell$ points $e_1+j(n/\ell)e_2$ have order $n$, and give $\ell$ representations of the same nonzero difference. Lemma~\ref{lem-theta-differences} excludes this. This proves the generic assertion pointwise at the same generic point for every $n$.

Over an algebraic closure a connected cyclic étale cover of degree $n$ is given by a line bundle $M$ of order $n$. Its coherent cohomology splits into the summands $H^1(C,M^i)$ for $0\le i<n$. For $i\ne0$ the summand has dimension one by Riemann--Roch. Put $L=(M^i)^{(1)}$; on tensoring the defining exact sequence of $B$ by $L$, its cohomology identifies $H^0(B\otimes L)$ with the kernel of $H^1(X,L)\to H^1(C,M^{2i})$. Both degree-zero nontrivial bundles have zero global sections. Avoidance makes this map bijective. Doubling permutes the nontrivial characters, so Frobenius is bijective there. The norm and pullback split the Jacobian up to an isogeny of odd degree, and the resulting Prym of dimension $n-1$ has $2$-rank $n-1$.

For a finite support $S$ put $N=\prod_{\ell\in S}\ell$. The result is immediate for empty $S$. For each fixed $k\ge1$ the parameters admitting a nonzero geometric $N^k$-torsion point on theta form a proper closed set. Indeed the relative Abel curve is closed, and its intersection with the nonzero finite étale $N^k$-torsion projects properly. The generic assertion excludes the generic point. This closed set has $O_k(q^{m(h-1)})$ rational points, where $h=\dim U$, by the upper bound of Lang--Weil \cite[Thm.~7.7.1]{Poonen}.

Fix $d=\operatorname{lcm}_{\ell\in S}|\GL_4(\F_\ell)|$. If a supported theta point has order not dividing $N^k$, one of its primary components has order divisible by $\ell^{k+1}$. By Theorem~\ref{thm-theta-field} this component is rational over $\F_{q^{md}}$. If $g$ is Frobenius at the parameter on the $\ell$-adic Tate module, then
\[
                 \det(g^d-I)\equiv0\pmod {\ell^{k+1}} .
\]
Indeed an integral matrix in Smith normal form fixing such a point after adding the identity has an elementary divisor divisible by $\ell^{k+1}$, allowing a zero elementary divisor.
    
For $s\in\Z_\ell^\times$, let $b_j(s)$ be the normalized Haar proportion in the multiplier-$s$ coset of $\mathrm{GSp}_4(\Z_\ell)$ on which $\det(g^d-I)=0\bmod\ell^j$. These functions are locally constant and decrease to zero at each $s$. To see the latter assertion, the coset is a translate of a smooth geometrically irreducible group. On it the indicated polynomial is nonzero: in a symplectic basis take diagonal entries $a,b,s/a,s/b$, choosing the two units to avoid the finite set of $d$th roots of unity and their $s$-multiples. A nonzero regular function on this coset has a Haar-null zero set. For detail, on a smooth coordinate ball its expansion is a convergent power series. A series in one variable that is not identically zero has isolated zeros; in several variables apply Fubini, excluding by induction the zeros of a nonzero coefficient in the last variable. No open ball can be contained in the proper algebraic zero set: at a smooth point the map of its regular local ring into its power-series completion is injective. Haar measure in the coordinates has a locally bounded density, as follows by translating a nonvanishing invariant top differential. This proves the asserted measure zero. Compactness now makes the convergence uniform: for each $\epsilon>0$ the increasing open sets $\{b_j<\epsilon\}$ cover $\Z_\ell^\times$, so one already covers it.

We give the finite-level counting argument to allow the multiplier $q^m$ to vary. At level $\ell^j$ choose a geometric primitive root of unity for the alternating pairing. Its symplectic frame space $V$ is geometrically integral by Lemma~\ref{lem-theta-monodromy}. For any matrix $g$ of multiplier $q^m$ the map $v\mapsto\mathrm{Frob}_{q}^{m}(v)g^{-1}$ preserves this component of the full frame space and defines its twist over $\F_{q^m}$. The associated datum descends: frames and roots of unity are already defined over a finite constant extension and $g$ has finite order. Each rational parameter with Frobenius conjugate to $g$ under $H=\Sp_4(\Z/\ell^j)$ contributes exactly $|C_H(g)|$ rational frames on that twist; all other parameters contribute zero. For fixed $j$ all these twists have $q^{mh}+O_j(q^{m(h-1/2)})$ points. One may restrict to an affine open by removing an $O(q^{m(h-1)})$ set. The full frame space is affine there. Embed it equivariantly into affine space using a finite generating set of its coordinate algebra over $\F_q$ and all deck translates. Twisting permutes the ambient coordinates followed by field Frobenius. The descended ambient vector space has the same dimension; the geometrically embedded component has bounded degree independent of $m$ and $g$. The uniform geometrically integral Lang--Weil estimate applies \cite[Thm.~7.7.1(i)--(ii)]{Poonen}. Dividing by $\#U(\F_{q^m})$ and summing the finitely many classes satisfying the congruence gives $b_j(q^m)+O_j(q^{-m/2})$, since each class has size $|H|/|C_H(g)|$. The full multiplier coset occurs by full geometric monodromy.

Combining the bounds with $j=k+1$, the upper limit of the exceptional proportion is at most $\sum_{\ell\in S}\sup_s b_{k+1}(s)$ (one function for each $\ell$). This tends to zero. The base $U$ is fixed throughout the two limits.

On a geometrically integral finite étale cover $V\to U$ of degree $e$, generic avoidance survives the extension of function fields. Each bad parameter downstairs has at most $e$ rational lifts, and every bad parameter upstairs lies over one downstairs. After any finite constant extension, every dense open $V^\circ$ thus has $o(q^{mh})$ bad points and $\#V^\circ(\F_{q^m})\sim q^{mh}$ by Lang--Weil.
\end{proof}

\begin{proof}[Verification of Example~\ref{ex-theta-prime-degree-correction}]
Take one geometric generic curve $X$ of an irreducible component of
$\mathcal M_2^1$ in characteristic two, over an algebraic closure of its
function field, using a fine level cover to obtain a universal curve if
needed. This curve is nonordinary. For each odd prime $\ell$,
\cite[Thm.~8.3]{OP} applies to this same $X$ and excludes every point of
order $\ell$ from its theta divisor. Proposition~8.1 of that paper then
makes every odd-prime-degree cyclic Prym ordinary. The argument uses the
same geometric generic point for every $\ell$; it asserts no finite-field
point in an intersection of infinitely many open subsets.
\end{proof}

\begin{corollary}[A square-level witness]\label{cor-theta-square}
After removing the proper incidence locus of nonzero $N$-torsion and extending constants so that $q\equiv1\bmod N^2$, there is a subset of the avoiding parameters recognized on $J[N^2]$ alone. Its proportion tends to $\prod_{\ell\in S}(1-\ell^{-1})(1-\ell^{-3})/|\Sp_4(\F_\ell)|$.
\end{corollary}
\begin{proof}
On a framed family the translated Abel map is proper, with closed image. The nonzero $N$-torsion is finite étale, so its intersection with that image projects to a closed subset of the base. The generic assertion makes this a proper subset. Remove it and choose a smooth geometrically integral affine open of the family in the prescribed locus. Descend the resulting data to a finite field $\F_q$, enlarging constants until $q\equiv1\pmod{N^2}$. The symplectic frame torsor $V$ at level $N^2$ has constant group $G=\Sp_4(\Z/N^2)$ and is geometrically integral by the lemma. For each $\ell\mid N$ consider all matrices $g_\ell=I+\ell H$ with $H\in\mathfrak{sp}_4(\F_\ell)$ invertible. Their product defines a union $\mathcal D$ of conjugacy classes in $G$. We compute the frequency of this union for parameters over every $\F_{q^m}$.

For $g\in G$, twist $V$ over $\F_{q^m}$ by $v\mapsto\mathrm{Frob}_q^m(v)g^{-1}$. This gives an affine descent datum split by an extension of degree dividing $|G|$ \cite[Tag 0245]{Stacks}. A rational point on the twist gives a frame $v$ with $\mathrm{Frob}_q^m(v)=vg$. A fibre over a parameter is empty or has $|C_G(g)|$ rational frames. Both twist and base are geometrically integral of dimension $h$. The Lang--Weil estimate is uniform here. To see why, embed $V$ equivariantly in affine space using a finite set of algebra generators of its coordinate ring together with all their deck translates. The action on the ambient coordinates is a permutation action. Descent of the ambient vector space gives an affine space over $\F_{q^m}$ of the same dimension. Over the algebraic closure the descended embedding differs only by a linear change of coordinates, so its defining equations have bounded number and degree independent of $m$; descent of the relevant finite-dimensional spaces of equations gives the same bound over $\F_{q^m}$. Lang--Weil with bounded complexity \cite[Thm.~7.7.1(i)--(ii)]{Poonen} therefore gives $q^{mh}+O(q^{m(h-1/2)})$ for each twist. Summing one twist per conjugacy class gives a proportion tending to $|\mathcal D|/|G|$.

The reduction kernel from $\Sp_4(\Z/\ell^2)$ consists of $I+\ell H$ with $H$ in the ten-dimensional symplectic Lie algebra, and reduction is onto by lifting symplectic bases. Multiplication by the symplectic form identifies these $H$ with symmetric four-by-four matrices, preserving nonsingularity. For completeness let $p_r$ be the probability that a uniform symmetric $r$-square matrix over $\F_\ell$ is nonsingular, with $p_0=1$, $p_1=1-1/\ell$. A nonzero top left entry leaves a uniform Schur complement of size $r-1$. If the entry is zero and the rest of the first row is nonzero, a basis change in the remaining coordinates makes that row $(1,0,\dots,0)$. The first two coordinates then span a nonsingular plane, and the residual symmetric block is uniform of size $r-2$. A zero first row is singular. Hence
\[
 p_r=(1-\ell^{-1})p_{r-1}+\ell^{-1}(1-\ell^{1-r})p_{r-2},
 \qquad p_4=(1-\ell^{-1})(1-\ell^{-3}).
\]
This gives the product in the corollary. For a fibre counted by $\mathcal D$, Frobenius minus the identity on the $\ell$-adic Tate module is $\ell$ times an invertible matrix. Its fixed subgroup on $(\mathbb Q_\ell/\Z_\ell)^4$ is exactly $J[\ell]$. Thus all rational $S$-torsion is killed by $N$. Theorem~\ref{thm-theta-field} with $d=1$ puts the geometric supported theta points in the same rational subgroup. Its nonzero elements were removed by the incidence condition.
\end{proof}

\section{Curves with specified torsion}
The behaviour on special fibres is visible in the equations of individual curves. The examples of orders $13$ and $15$ use a norm in a quadratic function field. The larger prime is obtained by counting a cover of degree four.

\begin{example}[A theta point of order thirteen]\label{ex-theta-thirteen}
Let
\[
 C/\mathbb F_2:\quad Y^2+X^2Y=X^5+X,\qquad P=\infty.
\]
This curve has genus two and $2$-rank one. Put
\[
 k=\mathbb F_2[u,v]/(u^2+u+1,\ v^2+u^2v+1)\simeq\mathbb F_{16},
 \qquad R=(u,v)\in C(k).
\]
Then $L=\mathcal O_C(R-P)$ has exact order $13$ and lies on the
Raynaud theta divisor. 
\end{example}
\begin{proof}
The substitution $x=X^{-1}$, $y=Y/X^2$ gives
$y^2+y=x^3+x^{-1}$. Its two Artin--Schreier poles have odd orders
$3$ and $1$. Riemann--Hurwitz gives $2g-2=-4+4+2=2$, and
Deuring--Shafarevich gives $f_C-1=2(-1)+2=0$, so $g=2$ and $f_C=1$.
There is one point $P$ above $X=\infty$, with
$\operatorname{ord}_P(X)=-2$ and $\operatorname{ord}_P(Y)=-5$.
The differential $dX/X^2=d(1/X)$ has divisor $2P$: over $x=0,\infty$ in the Artin--Schreier coordinate the different exponents are $2,4$ respectively, so $\operatorname{div}(dx)=2P$.
It is locally exact, and hence its corresponding section of the
rank-one sheaf $B^1$ has divisor $P$. Thus
$B^1\simeq\mathcal O_C(P)$ and the theta support is $C-P$.
Here the Frobenius twist is identified with the same equation over
$\mathbb F_2$; no choice of a twist over a nonperfect field is used.

The field presentation is explicit. Over $\mathbb F_4=\mathbb F_2(u)$,
putting $w=v/u^2$ gives $w^2+w=u^2$. Its trace to $\mathbb F_2$ is
$u^2+u=1$, so the second quadratic is irreducible. The relation
$u^3=1$ gives $u^5+u=1$, proving $R\in C(k)$.

Define
\begin{align*}
 A(X)={}&u(v+1)(X^6+X^3)+u^2vX^5+uX^4
                 +(uv+1)X^2+uX+u^2,\\
 B(X)={}&X^4+uX^3+X+1,\qquad F=A(X)+B(X)Y.
\end{align*}
Direct polynomial reduction in the displayed field gives
\begin{equation}
 A(X)^2+X^2A(X)B(X)+(X^5+X)B(X)^2=(X+u)^{13},
 \label{eq-theta-example-pr-1}
\end{equation}
and
\begin{equation}
 F(R)=0,\qquad F(\iota R)=u\ne0,
 \qquad\iota(X,Y)=(X,Y+X^2).
 \label{eq-theta-example-pr-2}
\end{equation}
The left side of \eqref{eq-theta-example-pr-1} is the norm $F\,\iota(F)$.
As $u\ne0$, the two points over $X=u$ are unramified and distinct.
The two norm identities imply that every finite zero of $F$ is $R$
and that its multiplicity is exactly $13$. There are no finite poles.
At $P$, the term $X^4Y$ has pole order $13$, while every other term
has smaller pole order. Therefore
\begin{equation}
 \operatorname{div}(F)=13R-13P.\label{eq-theta-example-pr-3}
\end{equation}
The class $R-P$ is nonzero: otherwise a rational function with that
divisor would give a degree-one map from a genus-two curve to
$\mathbb P^1$. Since $13$ is prime, \eqref{eq-theta-example-pr-3} proves its exact order.
Also $B^1\otimes L\simeq\mathcal O_C(R)$, so $L\in\Theta_{B^1}$.
Finally, the successive powers of $2$ modulo $13$ are
\[
 1,2,4,8,3,6,12,11,9,5,10,7,
\]
which are all the nonzero residues.
\end{proof}

\begin{example}[A theta point of composite order]\label{ex-theta-fifteen}
Let $k=\mathbb F_2[z]/(z^3+z+1)\simeq\mathbb F_8$, and let
\begin{equation}
 C/k:\quad Y^2+X^2Y=X^5+(z+1)X^3+X,\qquad
 P=\infty,\qquad R=(z^2,z).
 \label{eq-theta-example-ce-1}
\end{equation}
Then $C$ has genus two and $2$-rank one. The class
$M=\mathcal O_C(R-P)$ has exact order $15$, and its Frobenius twist
$M^{(1)}$ lies on the Raynaud theta divisor of $C$.

\end{example}
\begin{proof}
The reciprocal coordinate $x=1/X$, $y=Y/X^2$ gives
$y^2+y=x^3+(z+1)x+x^{-1}$. Its two poles have orders $3$ and $1$,
so the genus is two and the $2$-rank is one, by the Artin--Schreier genus and rank formulas
\cite[Lemma~2.6]{PZ}. The point $P$ is the unique point
above $X=\infty$, with pole orders $2$ and $5$ for $X$ and $Y$.
As in Example~\ref{ex-theta-thirteen}, $\operatorname{div}(dX/X^2)=2P$; consequently
\begin{equation}
 B^1_C\simeq\mathcal O_{C^{(1)}}(P^{(1)}),\qquad
 \Theta_C=C^{(1)}-P^{(1)}.
 \label{eq-theta-example-ce-2}
\end{equation}
The twist is necessary because the coefficients of \eqref{eq-theta-example-ce-1} are
in $\mathbb F_8$, not all in $\mathbb F_2$.

Define the following polynomials over $k$:
\begin{align*}
 A(X)={}&z+(z+1)X+(z^2+z)X^2+(z^2+z+1)X^3\\
        &+(z^2+z)X^4+(z^2+1)X^6+(z^2+z+1)X^7,\\
 B(X)={}&1+(z+1)X+z^2X^2+(z^2+z)X^3\\
        &+(z^2+z+1)X^4+X^5,\qquad F=A+BY.
\end{align*}
Reduction modulo $z^3+z+1$ gives the exact identities
\begin{align}
 A^2+X^2AB+(X^5+(z+1)X^3+X)B^2&=(X+z^2)^{15},
 \label{eq-theta-example-ce-3}\\
 F(R)=0,\qquad F(\iota R)&=z\ne0,
 \quad\iota(X,Y)=(X,Y+X^2).
 \label{eq-theta-example-ce-4}
\end{align}
Since $X=z^2$ is unramified, the norm
identity proves that the only finite zero of $F$ is $R$, with
multiplicity $15$. There are no finite poles. The leading term
$X^5Y$ has pole order $15$ at $P$, while $A$ has pole order at
most $14$. Thus
\begin{equation}
                       \operatorname{div}(F)=15(R-P).
 \label{eq-theta-example-ce-5}
\end{equation}

The class is nonzero, since a principal divisor $R-P$ would make
$C$ rational. Order $3$ is excluded by
$h^0(3P)=h^0(2P)=2$, because $2P$ is canonical. To exclude order
$5$, a function with divisor $5(R-P)$ would lie in
\[
 H^0(C,\mathcal O(5P))=\langle1,X,X^2,Y\rangle.
\]
Its $Y$ coefficient would be nonzero; after scaling it would be
$Y+a_2X^2+a_1X+a_0$. Its norm has coefficient $1$ at $X$, whereas
the monic polynomial $(X+r)^5$, $r=X(R)=z^2$, has coefficient
$r^4=z\ne1$ there. This is a contradiction. The only remaining
divisor of $15$ is $15$, proving the exact order. Equation \eqref{eq-theta-example-ce-2} puts the twisted class on the theta divisor.
\end{proof}

\begin{example}[An ordinary fibre at order 4159]\label{ex-theta-large}
Let $C/\mathbf F_2$ be the smooth projective model of
\begin{equation}
                  y^2+y=x+x^{-1}+(x-1)^{-1}.
 \label{eq-theta-example-lw-10}
\end{equation}
It is ordinary of genus two.  Its Raynaud theta support contains
at least four $\mathbf F_{128}$-rational points of exact order
$4159$.  Moreover
$\langle2,-1\rangle=(\mathbf Z/4159)^\times$.

\end{example}
\begin{proof}
There are exactly three simple poles in \eqref{eq-theta-example-lw-10}, at $0,1,\infty$.
The Artin--Schreier genus and $p$-rank formulas give genus two and
$2$-rank two; see \cite[Lemma~2.6]{PZ}.  The three totally ramified points are rational.
For a polynomial model one may put $h=x(x+1)$ and $Y=hy$, obtaining
\begin{equation}
               Y^2+(x^2+x)Y=x^5+x^3+x^2+x.
 \label{eq-theta-example-lw-11}
\end{equation}

There are three points over $\mathbf F_2$, precisely the three
ramified points.  Over
$\mathbf F_4=\mathbf F_2(u)$ with $u^2+u+1=0$, the only nonpole
$x$-values are $u,u^2$.  The right side of \eqref{eq-theta-example-lw-10} at these
values is respectively $u^2,u$, both of trace one to $\mathbf F_2$.
Neither has an Artin--Schreier preimage, so
\begin{equation}
                      \#C(\mathbf F_2)=\#C(\mathbf F_4)=3.
 \label{eq-theta-example-lw-12}
\end{equation}
If $\alpha_1,\ldots,\alpha_4$ are the Frobenius eigenvalues, then
$\sum\alpha_i=0$ and $\sum\alpha_i^2=2$.
The functional equation of the genus-two Weil polynomial
therefore gives
\begin{equation}
                          P(T)=T^4-T^2+4.
 \label{eq-theta-example-lw-13}
\end{equation}
Write $\beta_1,\beta_2$ for the roots of $T^2-T+4$.
The roots of \eqref{eq-theta-example-lw-13} occur in opposite pairs with squares
$\beta_1,\beta_2$.  For odd $m$ the Jacobian point-count formula
\cite[Theorem~19.1(b)]{Milne} gives
\begin{equation}
 \#J(\mathbf F_{2^m})=(1-\beta_1^m)(1-\beta_2^m)
                   =1-t_m+4^m,
 \quad t_m=\beta_1^m+\beta_2^m.
 \label{eq-theta-example-lw-14}
\end{equation}
The exact recurrence
$t_0=2,\ t_1=1,\ t_m=t_{m-1}-4t_{m-2}$ yields
\[
                  (t_0,\ldots,t_7)=(2,1,-7,-11,17,61,-7,-251).
\]
Consequently
\begin{equation}
                    \#J(\mathbf F_{128})=16636=4\cdot4159.
 \label{eq-theta-example-lw-15}
\end{equation}
Here the relative Frobenius twist has the same model, since the
equation is defined over $\mathbf F_2$.

Trial division by the integers from $2$ through
$\lfloor\sqrt{4159}\rfloor=64$ proves that $4159$ is prime.
The following exact modular calculations certify its order condition:
\begin{equation}
\begin{gathered}
 2079=3^3\cdot7\cdot11,\qquad 4158=2\cdot2079,\\
 2^{2079}\equiv1,\quad
 2^{693}\equiv2554,\quad
 2^{297}\equiv1245,\quad
 2^{189}\equiv102\pmod{4159}.
\end{gathered}
 \label{eq-theta-example-lw-16}
\end{equation}
They imply $\operatorname{ord}_{4159}(2)=2079$.
This order is odd, so $-1\notin\langle2\rangle$ and
$\langle2,-1\rangle$ has order $4158$.

Set $G=J(\F_{128})$, $H=G[4159]$, so $[G:H]=4$. Factor the étale Lang isogeny $\Phi-1$ of $J$ through $J/H$, and pull the resulting isogeny $J/H\to J$ back by $i_B$. The resulting degree-four cover $Y\to X$ is geometrically connected. Indeed a proper geometric monodromy subgroup would give a lift of the Abel curve through a nontrivial intermediate étale isogeny. Translating over the algebraic closure to base the Abel map at zero, the universal property of $J$ would then give a section of that isogeny as a homomorphism. Its degree would divide one. Thus $Y$ has genus five by Riemann--Hurwitz. For $t\in J(\F_{128})$, a lift $v$ through the Lang isogeny satisfies $\Phi(v)-v=t$. Its image mod $H$ is rational exactly when $t\in H$, in which case the entire four-point fibre is rational. The number of rational theta points in $H$ is therefore $\#Y(\F_{128})/4\ge(129-10\sqrt{128})/4>3$. Since Frobenius is bijective on $H^1(\mathcal O_C)$ for this ordinary curve, $H^0(B)=0$, so the origin is absent. Each of the points has exact order $4159$.
\end{proof}

\begin{corollary}[Prime powers on the ordinary example]\label{cor-theta-inert}
On the curve of Example~\ref{ex-theta-large}, let $n=\ell^r$ for an odd prime $\ell$ and suppose $\langle 2,-1\rangle=(\Z/n)^\times$. If a theta point has exact order $n$, then $\ell$ is $3$, $5$, or is congruent to $1,2,4,8$ modulo $15$.
\end{corollary}
\begin{proof}
Suppose $\ell$ is inert in $\mathbb Q(\sqrt{-15})$, so that $Q(T)=T^2-T+4$ is irreducible modulo $\ell$. By the characteristic polynomial in Example~\ref{ex-theta-large}, the square $\Phi$ of arithmetic power Frobenius satisfies $Q(\Phi)=0$ on the odd Tate module. The unramified quadratic integer ring $\mathcal O=\Z_\ell[T]/Q$ thus acts there. The module is free of rank two over $\mathcal O$, since it is finitely generated and torsion free (every nonzero scalar is a unit times a power of $\ell$). Write $R=\mathcal O/\ell^r$ and $\beta=T\bmod\ell^r$. A point $z$ of exact order $n$ has a unit coordinate in $R^2$, so $Rz$ has cardinality $n^2$ and $R\to Rz$ is injective.
 
Put $h=(\ell-1)/2$. The signed generation assumption and cyclicity of $(\Z/\ell^r)^\times$ imply that $4$ has order $h\ell^{r-1}$, since squaring the generators gives precisely the subgroup of squares. In the residue field $\F_{\ell^2}$ the norm of $\beta$ is $4$, and the norm kernel on $H_1=\langle\bar\beta,-1\rangle$ contains $-1$. If the kernel had order two, $H_1$ would have order $2h$ and would equal the unique subgroup $\F_\ell^\times$ of that order. Irreducibility rules this out. Thus $|H_1|\ge 2(\ell-1)$. On lifting to $H_r=\langle\beta,-1\rangle\subset R^\times$ the norm image grows by $\ell^{r-1}$. More explicitly $\operatorname{ord}(\beta)/\operatorname{ord}(\bar\beta)$ is a power of $\ell$ divisible by $\ell^{r-1}$ since the norm of $\beta$ is $4$ and $\operatorname{ord}(\bar\beta)$ is prime to $\ell$. Adjoining $-1$ multiplies the two orders by the same factor: in either local ring the only square roots of one are $\pm1$. Hence $|H_r|\ge 2(\ell-1)\ell^{r-1}$.
 
Riemann--Roch and $B^2=\omega_X$ give $\Theta=-\Theta$. A theta point $z$ puts the entire signed Frobenius orbit $A=H_rz$ on $\Theta$. By Lemma~\ref{lem-theta-differences}, counting pairs in $Rz$ gives $|A|(|A|-1)\le 2(n^2-1)$. The lower bound violates this estimate, since $2(\ell-1)(2\ell-3)>2\ell^2$ for every inert odd prime $\ell\ge7$. Finally the discriminant $-15$ has split residue classes $1,2,4,8$ modulo $15$, by quadratic reciprocity.
\end{proof}

\begin{example}[A theta point of order seven]\label{ex-theta-seven}
Over $\F_4=\F_2(u)$ with $u^2+u+1=0$, consider the smooth model of
\[
 Y^2+X^2Y=f(X),\qquad f=X^5+X^4+uX^3+u^2X^2+uX+u.
\]
Write $W$ for the point at infinity and $R=(1,u)$. The twist of $[R-W]$ is a theta point of exact order seven.
\end{example}
\begin{proof}
Substituting $X=u/t$, $Y=u^2t^{-2}(y+u)+u^2$ identifies the function field with $y^2+y=ut^3+t+u/t$. The pole orders $3,1$ give genus two and $2$-rank one \cite[Lemma~2.6 and preceding genus formula]{PZ}. Above infinity in the $X$-coordinate, $X,Y$ have pole orders two and five. On the affine curve the only possible singular abscissa is zero, where $f'(0)=u\ne0$. The function $F=(X+u)Y+X$ has a single pole of order seven, and its norm down to $\F_4(X)$ is
\[
 X^2+X^3(X+u)+(X+u)^2 f(X)=(X+1)^7.
\]
At the two points above one it has values $0,u^2$, so its divisor is $7(R-W)$. The class of $R-W$ is nonzero since a genus-two curve has no degree-one function. The differential $d(1/X)=dX/X^2$ is exact and regular with no finite zero: away from zero $X$ is an étale coordinate and at zero one has $dX/X^2=dY/f'(X)$. Its divisor is $2W$, and it therefore trivializes $B$ away from $W^{(1)}$ with a simple zero there. Hence $B([R-W]^{(1)})$ is the effective line bundle of $R^{(1)}$.
\end{proof}

\begin{example}[A fibre excluding all primitive-root primes]\label{ex-theta-primitive}
Take the smooth proper model of
\begin{equation}
 \begin{split}
 k&=\mathbb F_2[t]/(M(t)),\quad
 M(Z)=Z^{38}+Z^{14}+Z^{10}+Z^9+Z^8+Z^5+Z^2+Z+1,\\
 d&=t^3+1,\qquad
 C:\ y^2+y=A(u)^3,\qquad
 A(u)=(u^2+t^2u+t)/d.
 \end{split} \label{eq-theta-example-p-1}
\end{equation}
For its locally exact differential theta divisor $\Theta$, there is no
odd prime $\ell$ with $\operatorname{ord}_\ell(2)=\ell-1$ and
$\Theta\cap J_C[\ell](\bar k)\ne\{0\}$. This holds geometrically;
number-field GRH cannot change it.

\end{example}
\begin{proof}
Rabin's irreducibility test gives
$Z^{2^{38}}=Z$ modulo $M$ and
$\gcd(M,Z^{2^2}-Z)=\gcd(M,Z^{2^{19}}-Z)=1$.
Thus $k$ is the stated field and $d\ne0$. Reduction of the
Artin--Schreier polynomial by even powers leaves leading odd term
$(t^2/d^3)u^5$. There is a unique point $P$ at infinity, the genus
is two, and $K_C\sim2P$. The one-pole Artin--Schreier curve has
two-rank zero (equivalently, Cartier on the basis $du,u\,du$ has
stable rank zero). Hence $J_C[2](\bar k)=0$ and the unique geometric
theta characteristic is $\mathcal O(P)$. In characteristic two
the bundle of locally exact differentials is this theta characteristic,
so its theta divisor is $\Theta=C-P$. With relative Frobenius this
statement is on $C^{(1)}$; the same equations with coefficients squared
and the same scalar Frobenius give exactly the argument below.
In particular it is symmetric
and contains zero.

Put $B(u)=(tu^2+u+t^2)/d$. There are two maps to
$E:y^2+y=x^3$, given by $(A(u),y)$ and
$(B(u),y+(u^3+1)/d)$. Their equations follow from
\[
 (u^2+t^2u+t)^3+(tu^2+u+t^2)^3
 =d(u^3+1)^2+d^2(u^3+1).
\]
Their joint map is birational onto its image, since $u=B+tA$.
The image, whose normalization has genus two, cannot lie in an
elliptic translate in $E^2$; thus $J_C\to E^2$ is an isogeny.
Both maps take $P$ to zero. The duplication formula on $E$ is
$[2](x,y)=(x^4,y^4+1)$, so its fourth-power Frobenius is $[-2]$.
It follows that the $k$-Frobenius of $J_C$ is $[-2^{19}]$.
Indeed composing the difference with the isogeny gives zero,
and a homomorphism from a connected abelian variety into a finite
kernel is zero. 

A nonzero difference in $J_C$ has at most two ordered representations
as a difference of points on $\Theta$. For if
$R_1-S_1=R_2-S_2\ne0$, then
$R_1+S_2\sim R_2+S_1$. Either the effective divisors coincide,
which gives the same representation, or they belong to the unique
degree-two hyperelliptic pencil. The latter determines the sole
alternative representation $(\iota S_1,\iota R_1)$.

Suppose a primitive-root prime $\ell$ and a nonzero
$L\in\Theta[\ell]$ existed. Since the theta divisor is defined over
$k$ and symmetric, it contains $hL$ for
$h\in H=\langle2^{19}\rangle\subset\mathbb F_\ell^\times$.
Write $e=\gcd(\ell-1,19)$ and $m=(\ell-1)/e$.
It contains these $m$ distinct points and zero. Counting their
ordered nonzero differences in the cyclic subgroup gives
\begin{equation}
 m(m+1)\le2(\ell-1). \label{eq-theta-example-p-2}
\end{equation}
If $e=1$, this forces $\ell\le2$, impossible. If $e=19$,
it forces $m\le37$, hence $\ell\le704$ and
$\ell\equiv1\pmod{19}$. Exhaustive trial division of the eighteen
integers $19m+1$ with $m=2,4,\ldots,36$ gives exactly
\[
\begin{array}{c|rrrrrr}
 \ell&191&229&419&457&571&647\\ \hline
 \operatorname{ord}_\ell(2)&95&76&418&76&114&323.
\end{array}
\]
Only $419$ remains. Here $g=2^{19}\bmod419=119$, and $H$ contains
\[
 (g^0,g^{11})=(1,418),\quad
 (g^{19},g^{20})=(71,69),\quad
 (g^9,g^8)=(350,348).
\]
These are three distinct ordered pairs with the same nonzero
difference $2$ modulo $419$, contradicting Lemma~\ref{lem-theta-differences}.
\end{proof}

\begin{corollary}[The prime three on nonordinary curves]\label{cor-theta-three}
For every nonordinary genus-two curve over an algebraically closed field of characteristic two, every étale cyclic triple cover has ordinary Prym.
\end{corollary}
\begin{proof}
Nonordinarity makes Frobenius on $H^1(\mathcal O_C)$ nonbijective. Hence $H^0(B)\ne0$, so $B$ is the bundle of a point $W$ with $2W\sim K_X$. If a nonzero point of order three lay on theta, $3(R-W)$ would be principal for some $R\ne W$. A function with unique pole of order three at $W$ is impossible: Riemann--Roch gives $h^0(3W)=2=h^0(2W)$. Thus theta avoids all the nontrivial three-torsion. The eigenspace argument of Theorem~\ref{thm-theta-density} makes the Prym ordinary.
\end{proof}
 
\section{All odd conductors on a supersingular pencil}
\label{sec-theta-pencil}

For a cyclic étale cover of degree $n$, the primitive factor is the
isogeny summand of its Jacobian on which the deck characters have exact
order $n$. When $n$ is prime this is the Prym. In this section all covers
and torsion points may be defined over an algebraic closure. On a perfect
field the Frobenius twist in the definition of $B$ transports the
coefficients by a field automorphism. We use the Abel curve and its
theta characteristic on the corresponding twist. Squaring the parameter
permutes each finite field in the counts below.

\begin{theorem}\label{thm-theta-pencil}
For $t\notin\F_4$, let $C_t$ be the smooth projective model of
\[
 y^2+y=\left(\frac{u^2+t^2u+t}{t^3+1}\right)^3 .
\]
Over $\overline{\F_4(t)}$ this is a supersingular genus-two curve whose
Raynaud theta divisor contains no nonzero point of odd order. Every
connected cyclic étale cover of odd degree of this generic curve has
ordinary Prym.

Over $\F_{4^e}$ fewer than $(10e^3)^5$ parameters outside $\F_4$ admit
any nontrivial connected cyclic étale cover of odd degree whose primitive
factor has $2$-rank zero. Thus the proportion having positive primitive
$2$-rank for \emph{every} such cover tends to one. For $e=19$ at least
$274\,787\,348\,304$ parameters have this property.
\end{theorem}

\begin{proof}
The characteristic-two pencil on a product of supersingular elliptic
curves is due to Moret--Bailly \cite[théorème, 1(c) and 3]{MoretBailly}.
We give its equations to control how often a given torsion point occurs.
Put $E:Y^2+Y=X^3$, $A=E^2$, $h=t^3+1$. The leading odd term after
Artin--Schreier reduction of the displayed equation is
$(t^2/h^3)u^5$: removing the even powers of degrees $6,4,2$ changes
only coefficients of degree at most three. The single pole of order
five gives genus two, with one rational Weierstrass point $P$ at
infinity. Put $X=(u^2+t^2u+t)/h$. Two maps $f_i:C_t\to E$ are
\[
 f_1=(X,y),\qquad
 f_2=(X+t^{-2},\ y+u/t^2+X/t+t^{-3}).
\]
Indeed for $w=u/t^2+X/t+t^{-3}$ the equation
$u^2+t^2u+t=(t^3+1)X$ gives
$w^2+w=X^2/t^2+X/t^4+t^{-6}$, as required by the second elliptic
equation. Both maps extend by properness and send $P$ to $0_E$.
They have degree two: the coordinate $X$ determines $u$ up to the
two roots of a separable quadratic, and either elliptic ordinate
then recovers $y$. The automorphism $u\mapsto u+t^2$, $y\mapsto y$
fixes $f_1$ and negates $f_2$; composing it with $y\mapsto y+1$
fixes $f_2$ and negates $f_1$.

Let $v=(f_{1,*},f_{2,*}):J_{C_t}\to E^2$ and let
$w=(f_1^*,f_2^*):E^2\to J_{C_t}$ be the sum of the two pullbacks.
The diagonal composites are $[2]$. The cross composites
$f_{i,*}f_j^*$ vanish: the involution fixing $f_i$ and negating
$f_j$ equates the composite with its negative. Its image is
connected and killed by two. Hence $vw=[2]$ on $E^2$.
Equal dimensions show both maps are isogenies and their degrees
are powers of two. In particular $v$ identifies all odd torsion,
and $J_{C_t}$ is supersingular. Its unique geometric theta
characteristic is $\mathcal O(P)$, since $2P$ is canonical and there
is no nonzero geometric $2$-torsion. Its Raynaud theta divisor
is $T=C_t-P$.

A nonzero theta point of odd order maps to a pair of finite elliptic
points $(R,S)$ satisfying $x(R)+x(S)=t^{-2}$. Indeed a pole of either
abscissa occurs only at $P$, which maps to $(0_E,0_E)$.
The two abscissas recover the unique $t$ in the algebraic closure.
Hence at most $n^4-1$ parameters can meet the nonzero $n$-torsion
of $T$ for fixed odd $n>1$, and all those parameters are algebraic
over $\F_4$. The transcendental generic parameter avoids every such incidence.

For clarity, the primitive-character criterion follows by writing
the pushforward of the structure sheaf of the cyclic cover as
$\bigoplus_{j\bmod n} M^j$, where $M$ has exact order $n$.
Frobenius permutes the character spaces $H^1(M^j)$ by $j\mapsto2j$.
Every nontrivial space has dimension one by Riemann--Roch in genus two.
The exact sequence defining $B$ shows that a Frobenius arrow on this
orbit is zero precisely when its character lies on theta
\cite[\S8.1--8.2]{OP}. One may equivalently use absolute Frobenius,
in which case the arrows are semilinear. The $2$-rank of each orbit
is the dimension of its Frobenius-stable image. Thus the whole Prym
is ordinary if all nontrivial arrows are nonzero. The primitive factor
has $2$-rank zero precisely when each orbit in
$(\Z/n)^\times$ contains a zero arrow. The generic assertion follows.

Now let $t\in\F_{4^e}\setminus\F_4$. Because $\#E(\F_2)=3$ the
$2$-Frobenius endomorphism of $E$ squares to $[-2]$.
The isogeny over $\F_{4^e}$ shows that Frobenius on $J_{C_t}$ is
$[(-2)^e]$, including on the twist. The Abel curve $T$ is symmetric
and contains zero. Suppose a primitive factor of conductor $n>1$ has
$2$-rank zero. Let
\[
 s=\operatorname{ord}_n(2),\qquad d=\gcd(s,e),\qquad M=\varphi(n)/d .
\]
Each of the $\varphi(n)/s$ primitive doubling orbits in its character
subgroup meets $T$. In each orbit, $2^e$ preserves $T$ by Frobenius
and symmetry, so at least $s/d$ distinct characters lie on $T$.
Including zero gives $M+1$ points in a cyclic subgroup of order $n$.
Lemma~\ref{lem-theta-differences} bounds each nonzero difference by
two representations, giving
\[
 M(M+1)\le 2(n-1),\qquad n<10e^3.
\]
For the second inequality use $\varphi(n)\ge (2/3)n^{5/6}$ for odd
$n$: $(\ell-1)^6\ge\ell^5$ for $\ell\ge5$, this ratio increases
on prime powers, and the prime $3$ contributes at least
$2/3$ to $\varphi(n)/n^{5/6}$. Now $d\le e$ and
$(9/2)^{3/2}<10$. Summing the elementary incidence bound $n^4-1$
over odd $3\le n<10e^3$ proves the asserted polynomial bound. The
number of admissible parameters is $4^e-4$ for $e>1$.

For the sharper finite count let $J_4(n)=n^4\prod_{\ell\mid n}
(1-\ell^{-4})$ be the number of vectors of exact order $n$ in
$(\Z/n)^4$. Each bad parameter of conductor $n$ uses at least $M$
of these points on its own $D_t$. Distinct parameters use disjoint
sets, so the number is at most $\lfloor J_4(n)/M\rfloor$.
For $e=19$ test the odd integers below $68\,590$ by factoring $n$,
starting $s=\varphi(n)$ and repeatedly dividing $s$ by prime
divisors $r$ whenever $2^{s/r}=1\pmod n$. The inequality for $M$
leaves exactly
\[
 191,229,361,419,457,571,573,647,687,955,1083,1257,1371.
\]
For a more discriminating test, put $U=\langle2,-1\rangle$ and
$H=\langle2^{19},-1\rangle$ in $(\Z/n)^\times$. Symmetry and
Frobenius force theta to contain a full coset of $H$ in every coset
of $U$. Normalize one primitive theta point to $1$ by selecting
it as the generator of the cyclic group. Enumerate all choices
of one $H$-coset inside each $U$-coset, starting with $H$ in $U$.
Reject a partial choice whenever its union with $\{0\}$ contains
three representations of any nonzero difference. This is exhaustive
because adjoining packets preserves a violation. The test leaves
exactly $191$ and $229$. Here $M=10,12$, respectively. Using
$\lfloor J_4(n)/M\rfloor$ for those two bounds the number of bad
parameters by $362\,257\,876$.

The alternative elliptic maps above give a sharper count. Fix one
of these primes $\ell$ and put $N=\ell^2-1$. The $N$ nonzero points
of $E[\ell]$ give $N/2$ distinct abscissas; the involution $[-1]$
is the sole ambiguity. An \emph{unordered} pair of distinct abscissas
recovers $t$ from its sum. Let $h_\ell$ be the number of solutions
of $a^2=-1$ in $\F_\ell$. Call the unordered pair special if it is
represented by $(R,aR)$ for such an $a$. There are $Nh_\ell/8$
special pairs: the two independent signs and the swap give eight
distinct ordered representatives with coordinates in $E[\ell]$.
The remaining $N(N-2-h_\ell)/8$ are ordinary unordered pairs.

In the image of any cyclic subgroup with generator $(R,S)$ that
contributes primitive theta points, both coordinates are nonzero and
$x(R)\ne x(S)$. This follows from any contributing nonzero multiple,
since $\ell$ is prime. The full subgroup has one type: either
$S=aR$ with $a^2=-1$, or no nonzero multiple has that relation even
after independent signs or swapping. Two primitive multiples with
the same ordered abscissas differ by a common sign. A swap can give
two additional multiples only if $S=aR$ and $a^2=\pm1$. The case
$a^2=1$ gives equal abscissas, which is excluded. Thus each unordered
pair accounts for at most two of the $M$ theta points in the ordinary
case, or four in the special case. A bad parameter of either type uses
respectively at least $\lceil M/2\rceil$ or $\lceil M/4\rceil$
unordered pairs, and two distinct parameters cannot share a pair.
The resulting two-class bounds, summed for each prime, are
$33\,267\,936$ for $191$ ($h_{191}=0$) and
$57\,290\,700$ for $229$ ($h_{229}=2$). Subtracting their
sum and the four excluded parameters from $4^{19}$ proves the
stated bound. The accompanying program enumerates the full conductor
interval, the necessary packet choices, and both incidence counts.
The count is of parameters, and the degree-one cover has deliberately
been excluded since its Jacobian already has $2$-rank zero.
\end{proof}

\section{The ordinary quintic locus}
\label{sec-theta-quintic}
\begin{theorem}\label{thm-theta-quintic}
Over an algebraically closed field of characteristic two consider
\[
 C:\ y^2+y=ax+b/x+c/(x+1),\qquad abc\ne0.
\]
This curve has a connected cyclic étale cover of degree five whose
Prym has $2$-rank zero if and only if, for some $d\ne0,1$ and
$t\notin\{0,1,d,d^2\}$,
\[
 a=\frac{d^3(d+1)^3}{(t+d)^3(t+d^2)^2},\qquad
 b=\frac{at^5}{d^2},\qquad c=\frac{a(t+1)^5}{(d+1)^2}.
\]
In each such case the covering curve maps to a supersingular curve of
genus two. The triple $(\beta^2,\beta,\beta)$, where
$\beta^3+\beta+1=0$, satisfies the quintic criterion and admits no
primitive-zero cubic cover. None of the $27$ triples with
$a,b,c\in\F_4^\times$ admits a primitive-zero quintic cover even after
geometric base change.
\end{theorem}
\begin{proof}
Write $W_0,W_1,W_\infty$ for the ramification points above the three
simple poles. Each different exponent is two. Riemann--Hurwitz gives
genus two, and the two independent regular logarithmic differentials
$dx/x,dx/(x+1)$ are Cartier-fixed, so the curve is ordinary.
Put $B_0=W_0+W_1-W_\infty$. Then
$\operatorname{div}(dx)=2B_0$, and $\mathcal O(B_0)$ is the
exact-differential theta characteristic: the local generator of exact
differentials has, on the Frobenius twist, half the order of the
corresponding differential upstairs. We identify the curve with the
absolute-Frobenius notation over a perfect field as above.
The divisor $B_0$ is not effective up to equivalence. In fact, if
$B_0\sim R$, then $2R$ is canonical and $R$ is one of the three
ramification points. For $R=W_0,W_1$ this would equate two distinct
degree-one divisors; for $R=W_\infty$ it would put $W_0+W_1$ in
the hyperelliptic pencil. Neither is possible.
Doubling permutes the four nontrivial quintic characters transitively.
By the character calculation in the preceding proof, the required
cover exists exactly when $[R-B_0]$ has order five for some $R$.
Such $R$ is unramified: the class of each $W_i-B_0$ is $2$-torsion.

Put $h=x(x+1), v=hy$ and
\[
 v^2+hv=F=ax^5+(a+b+c)x^3+cx^2+bx.
\]
The basis $h^{-2},xh^{-2},vh^{-3},xvh^{-3}$ of $L(5B_0)$ follows
from orders $8,6,7,5$ at infinity, pole bounds at the two finite
ramification points, and Riemann--Roch. Here $x,h,v$ have respective
orders $-2,-4,-5$ at infinity, and $v$ has order one at both finite
ramification points. If $5(R-B_0)$ is principal, a function with this
divisor has order five at infinity and poles of order five at the two
finite points. After scaling it is
\[
 g=\frac{h(Ax+B)+(x+d)v}{h^3},\qquad d\ne0,1.
\]
Writing $t=x(R)$ and taking the norm under $v\mapsto v+h$ gives
$N(g)=K/h^5$, where
\[
 K=h\big((Ax+B)^2+(x+d)(Ax+B)\big)
       +(x+d)^2\big(ax^3+ax^2+(b+c)x+b\big).
\]
Its leading coefficient is $a$, so the required identity is
$K=a(x+t)^5$. Define $E=b+c+ad^2+a(t+1)$. Comparison of coefficients
is equivalent to
\begin{align*}
 A^2+A&=a(t+1),& bd^2&=at^5,& B&=dA+E,\\
 (b+c)d^2+c+a(t+1)&=at^4,&
 ad^2(t+1)+E^2+dE&=c+a(t+1).
\end{align*}
The first line and the first equality on the second line give the two
ratios $b_*=b/a=t^5/d^2$ and $c_*=c/a=(t+1)^5/(d+1)^2$.
Set $e=b_*+c_*+d^2+t+1$. The last equality says
$ae^2=N$ and direct factorization yields
\[
 e=\frac{(t+d)^4(t+d^2)}{d^2(d+1)^2},\qquad
 N=de+c_*+(t+1)(1+d^2)=\frac{(t+d)^5}{d(d+1)}.
\]
If $t=d$, vanishing of the norm makes both numerator conjugates vanish
over $t$, contrary to the prescribed divisor. With $t\ne d$, the
value $t=d^2$ would give $e=0$ and $N\ne0$. The identity
$a=N/e^2$ proves necessity. Conversely the prescribed parameters and
either root of $A^2+A=a(t+1)$ give the full norm identity. As
$t+d\ne0$ precisely one of the conjugate numerators vanishes over
$t$, so it has order five. The poles at $W_0,W_1$ and the zero at
infinity give $\operatorname{div}(g)=5(R-B_0)$.
The non-effectivity of $B_0$ makes $[R-B_0]$ nontrivial.
Consequently $z^5=g$ defines a connected étale cover $D\to C$,
and the character cycle gives its asserted Prym rank.

Choose $\rho^5=a$ and put $r=\rho(x+t)/h$. Since $g\iota(g)=r^5$,
the hyperelliptic involution $\iota$ lifts to the involution
$\sigma(v)=v+h$, $\sigma(z)=r/z$. This reflection inverts the deck
group and fixes one lift of each $W_i$ (its action on the five-point
fibre has the form $j\mapsto m-j$).
At each such lift the completed local ring is the one on $C$,
as the covering is étale; hence the different exponent is two.
The curve $D$ has genus six and the quotient $H=D/\langle\sigma\rangle$
has genus two by $10=2(2g_H-2)+6$. The pullback from $J_H$ has finite
kernel. Its norm to $J_C$ is invariant under the hyperelliptic
involution, which is $[-1]$ on $J_C$, so this norm is zero by
connectedness. The image therefore belongs to the Prym. It has
$2$-rank zero, hence so does $J_H$. A height-four polarized Newton
polygon of $2$-rank zero has all slopes $1/2$: any other slope and
its dual would require total multiplicity at least six.
Thus $H$ is supersingular.

Taking $d=\beta,t=\beta+1$ gives the specified $\F_8$ curve.
For the cubic test $L(3B_0)$ has basis $h^{-1},vh^{-2}$ (orders
four and three at infinity). Normalizing the coefficient of $v$ and
taking a norm as above gives
$(A^2+A)h+F/h=a(x+t)^3$. Comparison gives $b=at^3$,
$c=a(t+1)^3$, and hence the necessary condition
$(a+b+c)^3=abc$, which fails for $(\beta^2,\beta,\beta)$.

For a fixed triple the test can be made over its coefficient field
without searching over extensions. In the following polynomials $t$
is indeterminate. Set
\[
 D=(a/b)t^5,\quad E=b+c+aD+a(t+1),\quad
 P=(b+c)D+c+a(t+1)+at^4,
\]
\[
 R=c+a(t+1)+aD(t+1)+E^2,\qquad Q=DE^2+R^2 .
\]
The coefficient equations say $d^2=D$, $P=0$, $dE=R$. Over the
algebraic closure this is equivalent to $P=Q=0$ since squaring is
injective. Discard roots of $t(t+1)(D+t^2)$; then $d\ne0$
and $d=1$ would force $a(t+1)^5=0$. The argument with $N$ excludes
$t=d^2$. Thus all remaining roots give actual quintic parameters.
For $\F_4=\F_2[w]/(w^2+w+1)$ the monic gcd of $P,Q$ with these
factors removed is one for all $3^3$ ordered triples. The accompanying
program performs Euclidean division over this explicitly given field,
removing every multiplicity of the excluded roots. This last conclusion
concerns the split three-pole models at degree five.
\end{proof}

\section{Cubic and quintic covers on the stratum of two-rank one}
\label{sec-theta-rankone-small}
Over an algebraically closed field of characteristic two a genus-two curve of $2$-rank one has Artin--Schreier pole orders $1$ and $3$. Indeed its hyperelliptic cover is separable, the two-rank is the number of reduced poles minus one, and the different exponents sum to six. In a coordinate with the simple pole at zero and triple pole at infinity, remove even polar terms by an Artin--Schreier change and scale the coordinate. This gives
\begin{equation}\label{eq-theta-rankone-small}
                    C:\qquad z^2+z=x^3+ax+b/x,\qquad b\ne0 .
\end{equation}
The norm calculation below determines both the exceptional locus and its multiplicity; the reflection quotient makes the associated supersingular curve explicit. The finite-field assertions count the indicated normalized coefficient pairs. They require that the model is written over that field; the geometric normalization need not be defined over the original field of an arbitrary twist.

\begin{theorem}\label{thm-theta-rankone-small}
Every connected cyclic étale cubic cover of \eqref{eq-theta-rankone-small} has ordinary primitive part. Among its $156$ geometric cyclic étale quintic covers, exactly one has primitive $2$-rank zero if $ba^{16}=1$. All the other quintic primitive parts are ordinary. If $ba^{16}\ne1$ all $156$ are ordinary.

\end{theorem}
\begin{proposition}\label{prop-theta-rankone-reflection}
On the exceptional locus put $r=a^4$, choose $d^2+d=br$ and $\beta^5=b$, and set $u=1/x$, $v=u^2z$. The exceptional cover is the smooth normalization
\[
                   w^5=v+d u^2+au+a^2 .
\]
It maps by a degree-two reflection quotient onto the supersingular genus-two curve
\begin{equation}\label{eq-theta-rankone-target}
                  H:\qquad Y^2+Y=r^2T^5+(r/\beta)T^3+\beta^{-2}T+1 .
\end{equation}

\end{proposition}
\begin{corollary}\label{cor-theta-rankone-frobenius}
Suppose $a,b\in\F_q$, $q=2^m$, with $ba^{16}=1$. Arithmetic Frobenius acts on the unique line in $J[5]$ meeting $\Theta$ off the origin by the scalar $\epsilon=(-1)^{\operatorname{Tr}_{\F_q/\F_2}(a^{-3})}$. Point the descended cover at the rational simple-pole point. Its deck group becomes constant over extension degree exactly $\operatorname{ord}_{\mathbf F_5^\times}(q\epsilon)$. The numbers of exceptional coefficient pairs with $\epsilon=+1,-1$, respectively, are
\[
   (q+S_m)/2-1,\qquad(q-S_m)/2,\qquad
   S_m=\begin{cases}0&m\text{ odd},\\ -2(-2)^{m/2}&m\text{ even}.\end{cases}
\]
\end{corollary}
\begin{proof}[Proof of Theorem~\ref{thm-theta-rankone-small}, Proposition~\ref{prop-theta-rankone-reflection} and Corollary~\ref{cor-theta-rankone-frobenius}]
Write $P$ for the point of $C$ over $x=0$. The different exponents at zero and infinity are two and four, respectively, so $\operatorname{div}(dx)=2P$ and $B=\mathcal O(P)$ in the absolute-Frobenius coordinates used in Theorem~\ref{thm-theta-quintic}. Passing to the relative Frobenius twist carries the corresponding torsion points and lines equivariantly over a perfect finite field: its radicial map is bijective on geometric points and an isomorphism on geometric odd torsion. The local model is
\[
 v^2+u^2v=bu^5+au^3+u.
\]
Here $u,v$ have sole poles at $P$, of orders $2,5$. By Riemann--Roch and their distinct pole orders,
\[
 L(3P)=\langle 1,u\rangle,\qquad L(5P)=\langle1,u,u^2,v\rangle.
\]
A nonzero point of order $\ell$ on $\Theta$ is $[R-P]$ with a function having divisor $\ell(R-P)$. There is no function with pole order three. For $\ell=5$ normalize its leading coefficient to write $f=v+du^2+eu+h$. Its norm to $k(u)$ equals
\[
 bu^5+(d^2+d)u^4+(a+e)u^3+(e^2+h)u^2+u+h^2.
\]
If $u(R)=r$, the norm must be $b(u+r)^5$. Comparison gives $e=a,\ h=a^2,\ br^4=1,\ h^2=br^5=r$ and $d^2+d=br$. These are solvable precisely when $ba^{16}=1$. Conversely, at the resulting $r\ne0$ the two conjugate factors $f$ and $f+u^2$ have distinct values, so $f$ has its unique zero of order five at $R=(r,dr^2+ar+a^2)$. As $R\ne P$ the class is nontrivial, by injectivity of the degree-one Abel map. The two roots $d,d+1$ exchange $R$ and its hyperelliptic conjugate, whose classes are negatives since their sum is linearly equivalent to $2P$. These are all nonzero quintic theta points. There are $(5^4-1)/4=156$ lines. For degree three or five, doubling is transitive on the nonzero character indices, so the stable Frobenius rank calculation in the preceding section gives precisely the stated dichotomy. The divisor calculation and the nonprincipal class prove that the Kummer normalization is étale and connected.

Write $s=\beta(u+r)$. The norm identity $f(f+u^2)=s^5$ gives a reflection $\sigma(v)=v+u^2,\ \sigma(w)=s/w$. Its invariant function $U=w+s/w$ satisfies
\[
 U^5+sU^3+s^2U=w^5+(s/w)^5=u^2 .
\]
This identity follows by expanding in characteristic two. The fixed field is $k(u,U)$ since $w$ satisfies $w^2+Uw+s=0$ and $v$ is rational in $u,w$. Put
\[
 T=1/U,\qquad Y=\frac{(1+\beta^2U)u}{\beta U^3}+\beta rT^2 .
\]
Indeed the equation in $u$ has coefficients $1+\beta^2U,\ \beta U^3,\ U^5+\beta rU^3+\beta^2r^2U$. After dividing the quadratic equation in the usual Artin--Schreier coordinate, the terms $\beta^2r^2T^4+\beta rT^2$ disappear on adding $\beta rT^2$ to that coordinate. This gives \eqref{eq-theta-rankone-target}. The scaling $T=a^6\beta^2 t$ gives the equivalent equation $Y^2+Y=a^6(t^5+t^3+t)+1$, which is defined over the coefficient field. The alternative model $z^2+z=sx^3+x+s^5/x$ has parameter $s=a^{-3}$ after replacing $x$ in \eqref{eq-theta-rankone-small} by $x/a$. Its reflection equation $V^2+V=(t^4+t^2+1)(t+s^2)/s^2$ gives the same reduced model by $Y=V+t^2$. Conversely $u$ is rational in $T,Y$, so this is the complete quotient function field. Its single reduced pole of order five gives genus two and $2$-rank zero. A polarized abelian surface of $2$-rank zero has slopes all $1/2$, since any other dual pair of slopes would need total multiplicity at least six.

On the exceptional locus $a,r$ are rational over $\F_q$ and $br=a^{-12}=(a^{-3})^4$. Thus $d^q-d=\operatorname{Tr}(a^{-3})$. Frobenius fixes $R$ or takes it to its conjugate accordingly. As $[R-P]$ generates the exceptional line, this proves the eigenvalue. For descent, let $\Delta$ be the geometric fundamental group. A line $V\subset J[5]=\operatorname{Hom}(\Delta,\mu_5)$ has common kernel with cyclic quotient $G=\operatorname{Hom}(V,\mu_5)$ by evaluation. The rational point $P$ splits the arithmetic extension over the finite field. The finite $\Delta$-set $G$ with its translation action extends by the arithmetic action on $G$ fixing the origin; this yields the descended pointed cover. Arithmetic Frobenius acts on $G$ by $q/\epsilon=q\epsilon$ modulo five. Its multiplicative order gives the exact constant-deck extension.

Finally $a\mapsto a^{-1}$ permutes $\F_q^\times$. The sum of $(-1)^{\operatorname{Tr}(t^3)}$ over all $t\in\F_q$ is $\#E(\F_q)-q-1$ for $E:y^2+y=t^3$. Its trace over $\F_2$ is zero by direct enumeration, so the roots of its Frobenius polynomial $X^2+2$ give the displayed value of $S_m$. Removing $t=0$ and separating the two signs proves the count.
\end{proof}

For comparison, in the ordinary model $z^2+z=ax+b/x+c/(x+1)$ of Theorem~\ref{thm-theta-quintic}, the cubic norm comparison there gives $b=at^3,\ c=a(t+1)^3$. These conditions are also sufficient: with $h=x(x+1)$ take $\sigma^2+\sigma=a(t+1)$ and use the candidate $(z+\sigma)/h$ in the displayed cubic-pole space. Its zero polynomial is $ax^3+(a+\sigma^2+\sigma)x^2+(b+c+\sigma^2+\sigma)x+b=a(x+t)^3$. The root is off the branch locus and the two conjugate divisors give opposite nonzero torsion points. Eliminating $t$ gives $(a+b+c)^3=abc$. If $b+c\ne0$ the unique candidate $t=(a+c)/(b+c)$ works: writing $D=(a+b+c)^3+abc$, the identities $a(a+c)^3+b(b+c)^3=(a+b)D$ and $a(a+b)^3+c(b+c)^3=(a+c)D$ verify the two cubes. For $b=c$ the criterion forces $a=b=c$, and the two roots of $t^2+t+1$ work. On the locus $(a+b+c)^3=abc$ there is one exceptional cubic line among the $40$, or two when $a=b=c$. Off this locus all $40$ primitive parts are ordinary. The two-rank-one stratum has no exceptional cubic line.

\begin{example}\label{ex-theta-rankone-one}
For $a=b=1$ the quotient \eqref{eq-theta-rankone-target} with $\beta=1$ is $Y^2+Y=T^5+T^3+T+1$. The pointed deck group first becomes constant over $\F_{16}$. Over that field the relative class number of the quintic cover is $441^2=194481$.
\end{example}
\begin{proof}
Here $q=2$ gives $\epsilon=-1$ and $-2$ has order four modulo five. Both $d$ and $\mu_5$ lie in $\F_{16}$. The equation with $d$ is a pointed model over $\F_{16}$: the fibre over $P$ splits because its normalized leading coefficient is a fifth power. In fact for the local parameter $u^2/v$ at $P$, the leading coefficients of $u$ and $v$ in pole orders two and five are $1/b$ and $1/b^2$, by the curve equation, and here $b=1$. The other ramification point $u=0$ gives $f=a^2=1$ and splits as well.

The quotient $H$ has $3$ points over $\F_2$ and $9$ over $\F_4$: for $T\in\F_4$ the right side has absolute trace zero at every $T$. Its Frobenius polynomial is $X^4+2X^2+4$, and taking fourth powers of its roots gives $(X^2+4X+16)^2$. Thus $\#J_H(\F_{16})=441$. Over $\F_{16}$ take the two pullbacks of $J_H$ into the covering Jacobian via two distinct deck-conjugate reflections. Both are contained in the Prym: composing with the base norm gives a map fixed by the base hyperelliptic involution $[-1]$, hence zero by connectedness. Their intersection is finite, since the two reflections generate a nontrivial deck rotation, whose fixed part in the Prym is finite (the deck norm vanishes there and acts by five on the fixed subgroup). Pullbacks have finite kernel by the degree-two norm relation, and the dimensions sum to the Prym dimension four. Thus the Prym is $\F_{16}$-isogenous to $J_H^2$, proving the relative point count.
\end{proof}

\section{The two-primary comparison and real multiplication}
The preceding argument with odd translations has a useful integral variant in the residue characteristic.
\begin{theorem}\label{thm-theta-two}
Write $f$ for the $2$-rank of a genus-two curve over $\F_q$ of characteristic two. Let $d$ be the order of Frobenius on the geometric points of $J[4]$, taking $d=1$ at rank zero. Every geometric point of two-power order on $\Theta$ is rational over $\F_{q^d}$. In particular $d$ divides $12$ and $d\le6$.
\end{theorem}
\begin{proof}
The separable hyperelliptic map has $f+1$ branch points by the Artin--Schreier rank formula \cite[Lemma~2.6]{PZ}. Their doubled divisors are canonical. If $f=1,2$ the pairwise differences exhaust the $2^f-1$ nonzero geometric two-torsion points (injectivity of the Abel map and cancellation of a common index prove distinctness). For each such $T=[W-W']$, both orders of the pair represent $T$. By Lemma~\ref{lem-theta-differences} there are no others. The associated theta points $i_B(W),i_B(W')$ are killed by two since $2B\sim K_X$. Thus a nonzero two-torsion translation on $\Theta$ connects only two-torsion points.

Let $U=\Phi^d$, acting trivially on geometric four-torsion, and suppose a two-primary theta point $z$ is moved. In the étale Tate module $U-I$ is divisible by four. If $(U-I)z$ has order $2^s$, binomial expansion with $2^{s-1}$ as in the proof of Theorem~\ref{thm-theta-field} yields a difference of order two: for $j\ge2$ the extra divisibility is $2(j-1)-v_2(j)\ge1$. It follows that $z$ has order at most two and was already fixed, a contradiction. Finally $\GL_2(\Z/4)$ reduces to $\GL_2(\F_2)$ of element orders $1,2,3$ with an elementary two-group as kernel. The only orders upstairs are $1,2,3,4,6$; rank one gives $1,2$. More generally for a mixed support including two, take the least common multiple of this degree and the odd degree from Theorem~\ref{thm-theta-field}. If any odd component moves, the orbit argument in that proof isolates it, also killing the two-power orbit length of the two-primary component. If only the two-primary component moves, the squaring argument gives a two-torsion translate and forces the entire point to have order at most two, a contradiction. This gives a single field for mixed orders as well.
\end{proof}

\begin{theorem}\label{thm-theta-rm}
On the ordinary genus-two Hilbert--Blumenthal locus with a specified Rosati-invariant action by $\mathcal O=\Z[(1+\sqrt5)/2]$, the geometric generic Raynaud theta divisor has no nonzero odd torsion. In each nonempty open, for each finite odd support $S$, there are curves over finite fields, with their specified action over that field, avoiding every nonzero geometric theta point supported on $S$.
On any smooth geometrically integral framed open with the specified action, with or without a fixed full odd level, the proportion of such parameters tends to one over all extensions of its field of definition. The level may be divisible by primes in $S$. The same limit holds on every geometrically integral finite étale cover of the open and every dense open of such a cover.
\end{theorem}
\begin{proof}
Choose full auxiliary symplectic $\mathcal O$-level $h\ge3$ odd, coprime to the odd level $n$ to be studied, and fix the requisite roots of unity over the algebraic closure. The Hilbert--Blumenthal moduli scheme with principal polarization type $(\mathcal O,\mathcal O^+)$ is smooth in characteristic two by Deligne--Pappas \cite[Thm.~2.2, \S2.6]{DP}. At level $h$ and $hn$ it is geometrically irreducible by Yu \cite[Thm.~1.1]{Yu}. Restriction to the ordinary indecomposable locus gives the Jacobians of smooth genus-two curves with their curves defined on that moduli stack: in genus two the Torelli morphism is an immersion over $\Z$ and its image in characteristic two is the complement of the product locus \cite[Thm.~1.2]{Landesman}\cite[\S4]{CvdG}. Its pullback to this smooth reduced open is an isomorphism since the immersion has the whole underlying image there. Passing to full auxiliary level supplies a universal family.

The fibres of the forgetful covering to level $h$ are acted on simply transitively by $\operatorname{SL}_2(\mathcal O/n\mathcal O)$. In particular this is the full generic Galois image by irreducibility. Indeed the alternating determinant pairing takes values in the inverse different and its underlying integral pairing is the trace of the determinant divided by $\sqrt5$; inverse-different duality is perfect even modulo five \cite[\S\S2.11--2.13]{DP}. Frobenius twist preserves the odd representation by a similitude. In a local factor $R=\mathcal O/\mathfrak p^e$ any nonzero component of a vector can be sent to $\pi^v e_1$, $v<e$, by completing its primitive part to a determinant-one basis. A lower unipotent matrix with entry $j\pi^{e-1-v}$ gives the whole cyclic translate by $T=\pi^{e-1}e_2$ of prime order $\ell$ equal to the residue characteristic. Act identically on all other local components. Lemma~\ref{lem-theta-differences} now excludes the entire orbit from lying on theta. Level $h$ may be varied for each $n$ since testing for a geometric theta point is unchanged by passage to a finite cover. For finite $S$, use $n=N^2$ and the same open incidence condition at $N$ as above. The element $\mathrm{diag}(1+\ell,(1+\ell)^{-1})$ in the $\mathcal O/\ell^2$ factor is the identity modulo $\ell$ with invertible first difference divided by $\ell$, even if $\ell=5$. This conjugacy class occurs on rational fibres by the twist count in Theorem~\ref{thm-theta-density}. On each such fibre the rational supported torsion has exponent dividing $N$, and Theorem~\ref{thm-theta-field} places the geometric supported theta points there.

The locus is nonempty: on Example~\ref{ex-theta-large}, put $s=\pi+V$, where $\pi$ is Frobenius over $\F_2$ and $V$ its Verschiebung. From $\pi V=2$ and $\pi^4-\pi^2+4=0$ we get $s^2=5$. The three rational ramification points give constant étale two-torsion of rank four. Over the perfect base the reduced subgroup splits off, and Cartier duality from the polarization gives $J[2]\simeq(\Z/2)^2\times\mu_2^2$. On the two factors $\pi$ is respectively the identity and zero, and $V$ acts dually. Hence $s-1$ annihilates the whole group scheme $J[2]$. It factors through multiplication by two, and $T=(s-1)/2$ is an integral self-adjoint endomorphism satisfying $T^2+T-1=0$. This gives the required action.

For the density assertion fix one $\ell\in S$. The compatible fine Hilbert--Blumenthal level covers just used have full geometric image $\mathrm{SL}_2(\mathcal O\otimes\Z_\ell)$: at each level this is the transitive frame action on the geometrically connected full level cover. The trace pairing from the inverse different is perfect even at the ramified prime, so the arithmetic similitude of multiplier $s$ has $\mathcal O$-linear determinant $s$. On that determinant coset the four-dimensional polynomial $\det_{\mathbb Q_\ell}(g^d-I)$ does not vanish identically: take $g=\operatorname{diag}(u,s/u)$ with $u\in\Z_\ell^\times$ outside the finite forbidden set. The group over $\mathbb Q_\ell$ is geometrically connected, including in the split case, where it is a product of two special linear groups. The zero-measure and compactness proofs in Theorem~\ref{thm-theta-density} apply on its integral open group. The framed base without auxiliary level contains the full geometric monodromy seen after imposing fine level prime to $2\ell$. Its arithmetic multiplier cosets are therefore the full determinant cosets, and the finite-level frame count proves density one as in Theorem~\ref{thm-theta-density}. Every fixed full odd level is finite étale over this base. The bounded-fibre argument of that theorem applies to each geometrically integral component over its field of definition, every further geometrically integral finite étale cover and every dense open.

Directly, the geometric image $H'$ upstairs has finite index in the original image and is open. Dense open restriction preserves it by normality. Each actual arithmetic coset of $H'$ is analytically open in its determinant coset, so the same zero locus is Haar-null there. Compactness of the arithmetic image modulo $H'$ gives uniform convergence for its coset averages, including at five. The particular Frobenius class used in the square-level witness of Corollary~\ref{cor-theta-square} need not occur on a prescribed level.
\end{proof}

\begin{example}[An ordinary curve and Nori base change]\label{ex-theta-nori}
Let $k=\overline{\F}_2$, take $\alpha^2+\alpha+1=0$, and let $X$ be the smooth projective model of
\[
 y^2+x(x+1)y=x(x+1)(x^3+\alpha x+\alpha).
\]
It is ordinary of genus two. For $x_0\in X(k)$ and $K=\overline{k(t)}$ the canonical homomorphism $\pi^{\rm N}(X_K,x_0)\to\pi^{\rm N}(X,x_0)_K$ of Nori fundamental group schemes fails to be an isomorphism. Thus geometric ordinariness, which gives a full ordinary stratum for the odd étale levels above, also occurs in Pauly's family with nonconstant Frobenius-trivial bundles.
\end{example}
\begin{proof}
Divide by $x^2(x+1)^2$ and substitute $z=y/(x(x+1))$. The Artin--Schreier right-hand side has exactly three simple poles, at $0,1,\infty$. The genus and rank formulas \cite[Lemma~2.6 and its preceding genus formula]{PZ} give genus two and $2$-rank two. Pauly's parameters in equation~(3.1) are $(a,b,c)=(1,1,\alpha)$. The condition of his Proposition~4.1 reduces to $\alpha^2+\alpha+1=0$. His positive-dimensional varying family of stable Frobenius-trivial bundles has a generic moduli point defined over $K$ since a function field in one variable over $k$ embeds there. This point does not descend to $k$. By his Proposition~2.2 an isomorphism of the group schemes would imply descent, a contradiction \cite[Propositions~2.2 and 4.1 and proof of Corollary~4.2]{Pauly}. The transcendental parameter is essential to this argument.
\end{proof}

\section{Rational tests for cyclic covers}
A rational class-number test concerns one chosen field of definition. The geometric theta condition on a primitive character is preserved by extension of that field. We give an exact rational test and two curves on which its size estimates fail over every extension.

\begin{lemma}[The Abel sum]\label{lem-theta-abel-sum}
Let $C/\F_Q$ have genus $g\ge1$ in characteristic $p$, let $P\in C(\F_Q)$, and let $a:G=J_C(\F_Q)\twoheadrightarrow A$ be a nontrivial finite quotient of order prime to $p$. Write $D\to C$ for the pullback by $x\mapsto[x-P]$ of the Lang isogeny modulo $\ker a$. This is a geometrically connected constant $A$-cover split over $P$. Its relative class number $\#J_D(\F_Q)/\#J_C(\F_Q)$ is prime to $p$ exactly when every nontrivial character of $A$ over $\overline{\F}_p$ has nonzero value on
\[
 \sum_{j=0}^{g-1}\ \sum_{E\in {\rm Div}^{+}_j(C)(\F_Q)}
             [a([E-jP])]\in \F_p[A].
\]
Here the outer brackets denote the basis element in the group algebra.
\end{lemma}
\begin{proof}
The fibre at $P$ is the kernel of the quotient isogeny. If the geometric monodromy were a proper subgroup of $A$, the based Abel map would lift through a nontrivial intermediate étale isogeny onto $J_C$. The Jacobian universal property would split that isogeny by a homomorphism of abelian varieties of the same dimension, contradicting multiplicativity of degrees. For a complex character $\psi\ne1$ let $c_j(\psi)$ be the same sum at degree $j$, evaluated in $\psi$. Its generating series is the Euler product $L(\psi,T)$ indexed by closed points, because effective divisors factor uniquely and Frobenius acts on a Lang fibre by translation by the norm of its Abel class (reversing the Frobenius convention interchanges $\psi$ with $\psi^{-1}$). Each class of a degree-$j$ line bundle $M$ contributes $(Q^{h^0(M)}-1)/(Q-1)$ effective divisors. For $j>2g-2$ this number is constant on the classes, so $c_j=0$. With $\kappa=[K_C-(2g-2)P]$, Riemann--Roch and $M\mapsto K_C-M$ give, for $g-1\le j\le2g-2$,
\[
 c_j(\psi)=Q^{j+1-g}\psi(a(\kappa))c_{2g-2-j}(\psi^{-1}).
\]
Indeed after subtracting this multiple of the complementary divisor count the difference is constant on each degree, and the character sum of that constant vanishes. Thus $L(\psi,1)$ reduces modulo $p$ to the asserted evaluation. The regular representation splits into all the characters of $A$. Factoring its local Euler determinants gives $Z(D,T)/Z(C,T)=\prod_{\psi\ne1}L(\psi,T)$, and evaluation of the numerator polynomials at $1$ gives the relative class number. On reduction at a prime over $p$ the characters remain distinct because $p\nmid |A|$. Their product is nonzero precisely when every factor is nonzero.
\end{proof}

\begin{corollary}[The canonical class at a prescribed point]\label{cor-theta-pointed-canonical}
Let $g=2$, let $a:J(k)\twoheadrightarrow\Z/n$ have odd order prime to $p=\operatorname{char} k$, and suppose that $-1\in\langle p\rangle\subset(\Z/n)^\times$. If $a(\kappa)\ne0$ for $\kappa=[K_C-2P]$, the primitive factor of conductor $n$ of the $P$-split Lang cover has order prime to $p$ over $k$. In particular if $\kappa$ has a nonzero $r$-primary component at an odd prime $r\ne p$ with $\operatorname{ord}_r(p)$ even, there is such a pointed cover of degree a power of $r$.
\end{corollary}
\begin{proof}
For a faithful reduced character $\chi$ put $S_\chi=\sum_{R\in C(k)}\chi(a([R-P]))$. The genus-two hyperelliptic involution takes $[R-P]$ to $\kappa-[R-P]$, so $S_\chi=\chi(a\kappa)S_{\chi^{-1}}$. If $p^j=-1\bmod n$, then $S_{\chi^{-1}}=S_\chi^{p^j}$. The equality $S_\chi=-1$ would force $\chi(a\kappa)=1$, contradicting faithfulness. The product of the factors $1+S_\chi$ over the faithful characters is the reduced class number of the primitive factor, by the Euler-product and conductor decomposition in Lemma~\ref{lem-theta-abel-sum} and Proposition~\ref{prop-theta-constant-twists}. For the final assertion project the $r$-primary group onto a cyclic factor of order $r^e$ in which $\kappa$ has nonzero coordinate. The order of $p$ modulo this power is even, and the unit group of an odd prime power has the unique involution $-1$.
\end{proof}

\begin{corollary}[All cyclic quotients of a prescribed finite image]\label{cor-theta-fourier-quotients}

If $a(\kappa)=0$ there is a complementary test. Suppose $a:J(k)\twoheadrightarrow A$, where $A$ has odd exponent $n$ prime to $p$ and $\langle p,-1\rangle=(\Z/n)^\times$. Put $T=[0]+\sum_{R\in C(k)}[a([R-P])]$ in $\F_p[A]$. A nontrivial cyclic quotient of $A$ with rational primitive factor of order prime to $p$ exists precisely when
\[
 T\ne\frac{\#C(k)+1}{|A|}\sum_{h\in A}[h].
\]
\end{corollary}
\begin{proof}
Indeed character evaluation is an isomorphism over $\overline{\F}_p$ by Fourier inversion. The right side has the same augmentation and vanishes at every nontrivial character. A nonzero nontrivial evaluation therefore supplies a character and its cyclic image of conductor $m\mid n$. All faithful characters of that quotient are related by $p$-power or inversion: reduction $(\Z/n)^\times\to(\Z/m)^\times$ is surjective, and $a(\kappa)=0$ gives inversion invariance by the involution above. Thus every faithful evaluation is nonzero. Conversely a primitive factor of order prime to $p$ has each such evaluation nonzero by the same Euler factorization. This argument makes no requirement on the smaller-conductor factors of the cyclic quotient.
\end{proof}
\begin{example}[A genus-three obstruction at the prescribed point]\label{ex-theta-pointed-genus-three}
Over $k=\F_4$ let $D$ be the smooth model of $z^2+z=(t^2+t)^{-3}$, $P$ the point above infinity with $z=0$, and $W$ the point above zero. There is a cubic Lang quotient based at $P$ detecting $[K_D-4P]$ whose relative class number is even.
\end{example}
\begin{proof}
The poles of orders three and three give $g=3$ and two-rank one by \cite[Lemma~2.6]{PZ}. The hyperelliptic fibre at the ramification point $W$ gives $K_D\sim4W$. Map $D$ to $E:y^2+y=x^3$ by $x=1/(t^2+t),\ y=z$. The quadratic extension $t^2+t=1/x$ ramifies at $Q=(0,0)$ and $-Q=(0,1)$. The points $P,W$ map to $Q,O$, respectively, where $O$ is infinity. The nine points of $E(k)$ have exponent three: at an affine $(a,b)$ the line $y=b+a^2(x-a)$ has triple intersection there since $a^4=a$. Choose $a:E(k)\to\Z/3$ with $a(Q)=1$. Translate the corresponding Lang quotient isogeny $Y\to E$ by $Q$ and pull it back to $D$. The degrees two and three of the two geometrically connected covers are coprime, so the pullback is connected. On $D$ this is the Lang quotient for $a\circ f_*:J_D(k)\to\Z/3$ based at $P$, by the functoriality of $F-1$ and the Abel map for $f:D\to E$. It takes $[W-P]$ to $-1$ and so detects $4[W-P]$. The fibres of $Y$ above $Q,-Q$ consist of three rational points and one point of degree three, respectively.

For a separable double cover $X\to Z$ in characteristic two, comparison of the split, inert and ramified Euler factors modulo two gives $Z_X(T)=Z_Z(T)^2\prod_{v\ {\rm branched}}(1-T^{\deg v})\bmod 2$. Over $\F_4$ this says $H_X=H_Z^2\prod_v(1-T^{\deg v})/(1-T)$ for their reduced zeta numerators. The elliptic numerator $H_E=1+4T+4T^2$ reduces to one and $H_Y=H_E$ by isogeny. Hence the numerators of $D$ and the cubic pullback reduce respectively to $1-T$ and $(1-T)^2(1-T^3)$. The quotient vanishes at $T=1$, as claimed.
\end{proof}

\begin{corollary}[Even point counts]\label{cor-theta-even-counts}
Suppose $g=p=2$ and $N=\#C(\F_Q)$ is even. Let $r$ be an odd prime at which $2$ is primitive. If $|G/rG|>N$, some cyclic quotient of order $r$ gives an odd relative class number for the cover split over $P$. If $r\mid |G|$ and $r>N$, every such quotient does. For a curve of $2$-rank one the parity hypothesis holds over every finite extension.
\end{corollary}
\begin{proof}
Put $V=G/rG$. The degree-one Abel sum $[0]+\sum_R[[R-P]]$ in $\F_2[V]$ has augmentation one. All nontrivial characters on a cyclic $r$-quotient form a single squaring orbit. If every quotient failed, all nontrivial Fourier coefficients would vanish, since every nontrivial character of $V$ factors through such a quotient. Fourier inversion, with $|V|$ odd, would make every coefficient one. An unoccupied coset exists because $|V|>N$, is nonzero since $P$ maps to zero, and has coefficient zero. The same inversion on one prescribed quotient works when $r>N$. For a rank-one curve the two Artin--Schreier poles have orders one and three, so both are rational over every finite extension. The hyperelliptic involution pairs all other rational points.
\end{proof}

\begin{lemma}[A restriction on the Lang lower bound]\label{lem-theta-rational-rank}
Let $G=J(\F_Q)$ for a genus-two curve in characteristic two, $s=\sqrt Q$, $H\subset G$ and $d=[G:H]$. Then
\[
       \#(\Theta(\F_Q)\cap H)\ \ge\ (s-1)^2/d-2s.
\]
When this lower bound is positive, the rational $r$-torsion has dimension at most two in each of the following ranges:
\[
\begin{array}{l|cc}
     & H=G[r]& H=G[3r]\\\hline
 \operatorname{ord}_r(2)=r-1 & r\ge11&r\ge17\\
 \langle 2,-1\rangle=(\Z/r)^\times&r\ge29&r\ge41
\end{array}
\]
Here $r$ is prime. If the lower bound is greater than one, these ranges require $r>(|G|(2s+1))^{1/2}/(s-1)$ in the first column and one ninth of that threshold in the second.
\end{lemma}
\begin{proof}
The degree-$d$ Lang pullback along $i_B$ is geometrically connected by the lifting argument of Lemma~\ref{lem-theta-abel-sum}; translation to a based Abel map is permitted geometrically. It has genus $1+d$ and exactly $d$ rational lifts over each point counted on the left, none over any other rational point. The Weil bound gives the formula. When $C$ is ordinary, zero is absent from theta and positivity already forces a nonzero point; a bound greater than one always suffices.

If $\dim G[r]\ge3$, the fixed subspace in the four-dimensional symplectic $J[r]$ is not isotropic. The Weil pairing of two fixed vectors is then a primitive $r$th root of unity in $\F_Q$. Writing $Q=2^v$, we get $\operatorname{ord}_r(2)\mid v$. Positivity requires
\[
 |H|>2s|G|/(s-1)^2\ge2s(s-1)^2>Q^{3/2}\quad(Q\ge16).
\]
But $|H|\le cr^4$, with $c=1$ or $81$ in the respective columns. For $r$ primitive, $cr^4<2^{3(r-1)/2}$ from $r=11,17$ onwards in the respective columns. For signed generation $\operatorname{ord}_r(2)\ge(r-1)/2$, and $cr^4<2^{3(r-1)/4}$ from $r=29,41$ onwards. At these four initial values one compares $14641,6765201,707281,228886641$ with $2^{15},2^{24},2^{21},2^{30}$ respectively. Incrementing $r$ by two multiplies the left side by less than two and the right side by at least $2^{3/2}$. All ranges force $Q\ge16$ if the rational subspace has dimension three. The contradiction proves the rank bound. With rank at most two, $|H|\le cr^2$; solving the inequality for a lower bound strictly exceeding one gives the asserted thresholds.
\end{proof}

\begin{corollary}[Failure of the size test at fixed support]\label{cor-theta-rational-tail}
Fix any genus-two Jacobian over $\F_q$ of characteristic two and a finite set $S$ of odd primes. For each $\ell\in S$ put $d_\ell=\operatorname{ord}(F\mid J[\ell])$ and $C=\prod_{\ell\in S}\ell^{v_\ell(\#J(\F_{q^{d_\ell}}))}$. For every $m\ge1$,
\[
  |J(\F_{q^m})\{S\}|\le C\prod_{\ell\in S}\ell^{4v_\ell(m)}\le Cm^4.
\]
Consequently the Lang lower bound of Lemma~\ref{lem-theta-rational-rank} fails to be positive at every subgroup supported on $S$ as soon as $q^m\ge16$ and $q^{3m/2}\ge Cm^4$. These conditions persist beginning with the first such $m\ge4$.
\end{corollary}
\begin{proof}
On $T_\ell J$ put $U=F^{d_\ell}-I\in\ell M_4(\Z_\ell)$. The identity $(I+U)^m-I=mUV$, with
\[
 V=I+\sum_{j=2}^m \frac1j\binom{m-1}{j-1}U^{j-1}\equiv I\pmod\ell,
\]
holds integrally because $j-1-v_\ell(j)\ge1$ when $j\ge2$ and $\ell$ is odd. Taking determinants counts the $\ell$-primary subgroup in the extension of degree $md_\ell$; it contains the subgroup in degree $m$. Multiplication of the resulting inequalities over $S$ gives the bound, since the product of the indicated prime powers divides $m^4$. A positive Lang lower bound for $Q=q^m\ge16$ requires $|H|>Q^{3/2}$ by the lemma. Finally $q^{3/2}>(1+1/m)^4$ for $m\ge4$.
\end{proof}

\begin{corollary}[A single theta point and its primitive factor]\label{cor-theta-signed-orbit}
Let $n>1$ be odd. If $\langle2,-1\rangle=(\Z/n)^\times$ and $\Theta$ has a geometric point of exact order $n$, then the corresponding connected cyclic cover of degree $n$ has primitive factor of $2$-rank zero. For $n=\ell^a$ this factor is isogenous to the Prym over the unique intermediate cover of degree $\ell^{a-1}$.
\end{corollary}
\begin{proof}
Twisting identifies the prime-to-two torsion classes of the base with those on $X$. The map from the one-dimensional coherent cohomology of a character to that of its double is zero exactly when the corresponding class lies on $\Theta$, by the relative Frobenius sequence in the proof of Theorem~\ref{thm-theta-density}. Serre duality and $B^2=\omega_X$ give $h^0(B\otimes L)=h^0(B\otimes L^{-1})$. Thus the two inverse primitive characters yield zero arrows. Every doubling orbit of primitive characters contains at least one of the two if $2$ and $-1$ generate. Frobenius is nilpotent on each such orbit, proving the result. For a prime power the norm to the indicated intermediate cover projects onto the characters of order dividing $\ell^{a-1}$. Its connected kernel realizes precisely the remaining character factor up to isogeny.
\end{proof}

\begin{example}[Three-primary torsion and an order-thirteen point]\label{ex-theta-three-primary}
For the curve of Example~\ref{ex-theta-thirteen}, the geometric three-primary subgroup meets theta only at zero.
\end{example}
\begin{proof}
The model $y^2+y=x^3+x^{-1}$ has four points over each of $\F_2,\F_4$: besides the two poles, $x=1$ contributes two, and for the two remaining $x$ in $\F_4^\times$ the right side has absolute trace one. The genus-two functional equation gives $P(T)=T^4+T^3+2T+4$ as the Frobenius polynomial. In $\F_3[T]$, $P$ divides $T^{20}-1$, and
\[
 \det(1-F^{20})=\operatorname{Res}(P,T^{20}-1)
       =1\,099\,812\,538\,656=3^4\cdot13\,577\,932\,576.
\]
For example the resultant is the determinant of one minus the twentieth power of the companion matrix with last column $(-4,-2,0,-1)^t$. Cayley--Hamilton makes all of $J[3]$ rational in degree twenty. The displayed cofactor is prime to three, so the rational three-primary subgroup is exactly $J[3]$. Theorem~\ref{thm-theta-field} puts every three-primary theta point there, and Corollary~\ref{cor-theta-three} excludes nonzero three-torsion. The origin occurs because $B$ is effective.
\end{proof}

\begin{example}[Two obstructions over all extensions]\label{ex-theta-size-obstructions}
For the ordinary curve of Example~\ref{ex-theta-large}, over $Q=4^m$, every prime $r\mid |G|$ satisfies $rN<2|G|$. For the rank-one curve of Example~\ref{ex-theta-seven}, over the same fields, $|G/rG|<N$ for every odd prime $r$ at which $2$ is primitive. Thus the inequalities $N\ge2|\ker a|$ for an order-$r$ quotient, and the sufficient size test in Corollary~\ref{cor-theta-even-counts}, respectively, can fail in every extension even in the presence of the indicated geometric witnesses.
\end{example}
\begin{proof}
For the ordinary curve the characteristic polynomial over $\F_4$ is $(T^2-T+4)^2$ by \eqref{eq-theta-example-lw-13}. If $t_m$ is the sum of the $m$th powers of the roots of the quadratic, then $e=Q+1-t_m>0$, $|G|=e^2$ and $N=2e-(Q+1)$. Therefore $rN\le eN<2e^2$.

For the second curve use $y^2+y=ux^3+x+u/x$, $u^2+u+1=0$. Counting the two poles and the trace-zero values of the right side at nonzero $x$ gives $N_1=6$, $N_2=28$ over $\F_4,\F_{16}$. The two counts and the functional equation give $A(T)B(T)=(T^2-T+4)(T^2+2T+4)$. Write $t_m,w_m$ for the respective power sums and put $e=Q+1-t_m$, $h=Q+1-w_m$. Then $|G|=eh$, $N=Q+1-t_m-w_m\ge L_m=4^m+1-4\cdot2^m$, and $4\mid e$ since $t_m\equiv1\pmod4$ for $m\ge1$.

Put $k=\dim_{\F_r}G[r]$, so $|G/rG|=r^k$. For $r\ge5$, $\operatorname{Res}(A,B)=36$ gives two stable planes in $J[r]$. On the second plane $F^3=8$ since $(T-2)B(T)=T^3-8$. A fixed vector for $F^m$ there implies $r-1\mid3m$. If $k\ge2$ and this plane has no fixed vector, the first plane is fixed by $F^m$, giving $r-1\mid2m$ by its determinant. Hence $r\le3m+1$ whenever $k\ge2$. For $m\ge10$ one has $(3m+1)^4<L_m$: at ten these numbers are $923521$ and $1044481$, and thereafter the left grows by a factor less than two while $L_{m+1}>4L_m$. This settles $k\ge2$ and also $r=3$, for which $r^k\le81$. For $k=1$ with $r\mid e$ use
\[
 r\le e/4\le (Q+1+2\sqrt Q)/4<Q+1-4\sqrt Q.
\]
Otherwise the second plane has a fixed vector since $r\mid h$, and $r\le3m+1$. The case $k=0$ is immediate. For $m\le9$ the two recurrences $t_m=t_{m-1}-4t_{m-2}$ and $w_m=-2w_{m-1}-4w_{m-2}$, initialized by $(2,1)$ and $(2,-2)$, give the table. The last row is the maximum of $r^{\min(4,v_r(eh))}$ over the primitive-root prime divisors of $eh$, with empty maximum one; factoring $e$ and $h$ separately gives the displayed bounds.
\[
\begin{array}{c|rrrrrrrrr}
m&1&2&3&4&5&6&7&8&9\\\hline
N&6&28&60&256&996&3976&16764&66016&260340\\
\text{bound}&1&9&19&13&1&81&1&13&361
\end{array}
\]
This proves the second inequality for every $m$.
\end{proof}

\begin{corollary}[Finite tests for the doubling orbit]\label{cor-theta-generators}
Let $n\ge3$ be odd. The subgroup $\langle2,-1\rangle$ is the full group $(\Z/n)^\times$ exactly when it contains the residue class of each prime $p\nmid n$ with $p\le3(\log n)^2$. For $\log n\ge60$, the shorter list $p<2(\log n)^2$ suffices.
\end{corollary}
\begin{proof}
By Alpöge's theorem every Dirichlet character of every modulus has its nontrivial zeros on the critical line \cite[Dirichlet zero theorem]{Alpoge}. Bach's coprime generator bound, in the formulation of \cite[\S1.1]{LLS}, now applies unconditionally. An omitted unit in a proper subgroup must have an omitted prime factor whenever it is represented by a positive integer coprime to $n$. This gives the first test. For the second put $L=\log n$, $l=\log L$. By the corrected Theorem~1.1(1) of \cite{LLS} a prime outside a proper subgroup, coprime to $n$, is at most $(L+B)^2$ where $B\le 2l+3+2\omega(n)l^2/L$. As $n$ is odd, $\omega(n)\le 2+L/3$ for $L\ge60$: if it has at most seven distinct prime factors the assertion is immediate, and otherwise the product of the seven least odd primes exceeds $e^{15}$ and each subsequent prime exceeds $e^3$. Thus $B/L\le (2l+3+(2/3+4/L)l^2)/L$. Each summand decreases for $L\ge60$. Using $\log60<4.1$ bounds the value at $60$ by $0.4<\sqrt2-1$. The resulting prime lies strictly below $2L^2$. The inequalities needed here follow, for example, from the exponential series. These are tests only of the subgroup of units. Theta incidence requires the geometric arguments above.
\end{proof}

\begin{corollary}[Prime conductors after adjoining a factor three]\label{cor-theta-candidate-conductors}
Suppose $q\equiv5\pmod8$ is a prime for which $2$ is primitive. Then $\langle2,-1\rangle=(\Z/3q)^\times$. Under the Riemann hypotheses for the Dedekind zeta functions of $K_m=\mathbb Q(\zeta_m,2^{1/m})$ for every squarefree $m$, such $q$ have natural density $\frac12\prod_\ell(1-1/(\ell(\ell-1)))$ among all primes.
\end{corollary}
\begin{proof}
The order of $2$ modulo $3q$ is $q-1$. A power equal to $-1$ modulo $q$ has even exponent since $q\equiv5\pmod8$, whereas a power equal to $-1$ modulo three has odd exponent. Adjoining the sign doubles the order of the subgroup, giving every unit.

For odd squarefree $m$, the prime $2$ is unramified in $\mathbb Q(\zeta_m)$, so $T^m-2$ is Eisenstein at a place above $2$. Its splitting field $K_m$ has degree $m\varphi(m)$ and group $(\Z/m)\rtimes(\Z/m)^\times$. The automorphism acting by multiplication by $2$ on the translation subgroup has commutators generating that whole subgroup. The maximal abelian subfield is therefore $\mathbb Q(\zeta_m)$. It meets $\mathbb Q(\zeta_8)$ in $\mathbb Q$, so the same holds for $K_m$. For $q\equiv5\pmod8$ the element $2$ is a quadratic nonresidue. For an odd prime $r$, outside the ramified primes, $r$ divides the index of $\langle2\rangle$ modulo $q$ exactly when $q$ splits completely in $K_r$. For a finite set of such $r$, the splitting fields have compositum $K_{\prod r}$: roots of the individual degrees yield the root of the product degree by Bézout, and the corresponding roots of unity generate the cyclotomic part. Thus inclusion--exclusion with $q\equiv5\pmod8$ gives the terms $\mu(m)/(4m\varphi(m))$ for squarefree odd $m$. Lenstra's Theorem~3.1 with base $\mathbb Q$, multiplicative subgroup generated by $2$ and specified Frobenius $5$ in $\mathbb Q(\zeta_8)$ justifies the limit under the hypotheses stated \cite[\S2, Theorem 3.1]{Lenstra}. The absolutely convergent product is one fourth of the product over odd primes, giving the stated value. For instance $q=5$ gives the signed orbit at order fifteen in Example~\ref{ex-theta-fifteen}. The argument supplies candidate orders; their occurrence on an individual curve requires a divisor calculation. For odd prime $m$, complex conjugation does not commute with the order-$m$ translation in $\mathrm{Gal}(K_m/\mathbb Q)$. These fields are neither abelian nor CM, and the Dirichlet zero theorem in Corollary~\ref{cor-theta-generators} does not give the zeta hypotheses of this density computation.
\end{proof}

\section{Constant twists and the first rational two-torsion}
The primitive part of a cyclic cover can have positive geometric $p$-rank although it has no rational $p$-torsion. The Frobenius orbit of a faithful character controls how often this distinction can disappear on twisting.

\begin{proposition}[Rational ranks in the constant twists]\label{prop-theta-constant-twists}
Let $D\to C$ be a geometrically connected cyclic étale cover of degree $n>1$ prime to $p$, with constant deck group over a finite field $k$ of characteristic $p$. Let $B$ be the primitive factor of conductor $n$, put $f=\dim_{\F_p}B[p](\bar k)$ and $d=\operatorname{ord}_n(p)$. For the $n$ constant twists indexed by $t\in\Z/n$ put $b_t=\dim_{\F_p}B_t(k)[p]$. Then
\[
 d\mid b_t,\qquad \sum_{t\in\Z/n}b_t\le f\le(g(C)-1)\varphi(n).
\]
In particular at most $\lfloor f/d\rfloor$ twists have nonzero rational $p$-primary torsion. When $g(C)=2$, $p$ generates $(\Z/n)^\times$, and $B$ is ordinary, precisely one twist has such torsion after replacing the ground field by a finite field rationalizing $B[p](\bar k)$ and taking the twists there.
\end{proposition}
\begin{proof}
The conductor projector in $\Z_p[\Z/n]$ exists since $p\nmid n$. It selects the faithful characters on $V=B[p](\bar k)$, also if $B$ is defined as the connected image of an integral multiple of the rational projector with denominator dividing $n$. The intermediate cover of degree $e\mid n$ has genus $1+e(g(C)-1)$ by Riemann--Hurwitz. Additivity of dimensions under the conductor projectors, or Möbius inversion on $e\mid n$, gives $\dim B=(g(C)-1)\varphi(n)$. Thus $f\le\dim B$.

Choose a generator $\sigma$. Arithmetic Frobenius $F$ commutes with it and the twist has descent action $\sigma^tF$. Over $\overline{\F}_p$ write $V=\bigoplus V_\chi$ after scalar extension. On $V_\chi$ the contribution to $b_t$ is the dimension of the eigenspace of $F$ for $\chi(\sigma)^{-t}$. For a fixed faithful $\chi$ these $n$ eigenvalues are distinct. Their ordinary eigenspaces form a direct sum without any semisimplicity hypothesis on $F$. Summing gives the middle inequality. Each rational fixed space is a module over the faithful summand of $\F_p[\Z/n]$. This summand is a product of fields of degree $d$, by the orbits of multiplication by $p$ on the primitive $n$th roots. Its module dimensions over $\F_p$ are multiples of $d$. If $V$ is rational over the ground field, $F=1$ and then only $t=0$ can fix a nonzero vector, since every character is faithful. Under the final hypotheses $f=\varphi(n)>0$, giving equality in the bound.
\end{proof}

If a rational point of $C$ must split, the twist is determined by that requirement for constant deck group. Even for a geometrically cyclic cover with descent acting on the geometric generator by $\sigma\mapsto\sigma^a$, twisting cannot improve the rational primitive torsion after recovering a point above that base point. Indeed start with a pointed model and label its geometric fibre by $\Z/n$ using the chosen point as zero. Over a degree-$m$ extension the $t$-twist acts on the fibre by $x\mapsto a^m x+t(1+a+\cdots+a^{m-1})$. A fixed $x$ gives a deck translation conjugating the entire descent action back to that of the pointed model. The original rational torsion therefore embeds in the primitive factor over that extension.

\begin{example}[The first torsion field for thirteen twists]\label{ex-theta-ordinary-prym-twists}
The rank-one curve of Example~\ref{ex-theta-seven} has, over $k=\F_{256}$, a pointed cyclic étale cover of degree thirteen whose twelve-dimensional Prym is ordinary. Among its thirteen twists, one has its first nonzero rational two-torsion over the extension of degree seven and each other twist over that of degree ninety-one. In each case all the geometric two-torsion is rational over that first extension.
\end{example}
\begin{proof}
Use the model $Y^2+X^2Y=uX^5+X^3+uX$, obtained from $y^2+y=ut^3+t+u/t$ by $X=1/t,\ Y=X^2y$, and let $W$ denote its point at infinity. Write $k=\F_2[z]/(z^8+z^4+z^3+z+1)$, encoding coefficients as binary integers, with $u=188$. The two quadratic Frobenius factors in Example~\ref{ex-theta-size-obstructions} give $\#J(k)=65520=13\cdot5040$: the traces of the fourth powers on the two planes are $17$ and $-16$, respectively. The cyclic thirteen-component of $J(k)$ is generated by the Mumford divisor $\Delta=(X^2+80X+237,106X+207)$. Put $5040Q=a(Q)\Delta$. For the points $R\in C(k)$ the numbers in the thirteen fibres of $a([R-W])$, in order starting from zero, are
\[
 (44,19,18,18,16,19,16,16,19,16,18,18,19).
\]
Here is a finite verification of the divisor arithmetic in this table. Include $W$ with class zero, loop over $0\le x,y<256$, and retain exactly the pairs satisfying the equation in $k$. They give $(X-x,y)$. Multiply each by $5040$ by repeated doubling and addition, reducing after each operation. To add two pairs $(U_i,V_i)$ cancel $H=\gcd(U_1,U_2,V_1+V_2+X^2)$ from both supports, and interpolate $V\equiv V_i\bmod U_i/H$, of degree less than $\deg U$, where $U=U_1U_2/H^2$. Impose the binary linear conditions $U\mid V^2+X^2 V+uX^5+X^3+uX$. They select the unique interpolation with the prescribed multiplicities: at a shared unramified branch the derivative in $Y$ is nonzero, and the branch at $X=0$ has multiplicity at most one in a reduced pair since the derivative of the right side there is $u$. For $\deg U>2$ replace $U$ by the monic quotient of this last numerator by $U$, and replace $V$ by $V+X^2$ modulo the quotient. This is reduction by the divisor of $Y+V$. The thirteen multiples of $\Delta$ are distinct and $13\Delta=0$ under this procedure. Tally the resulting $256$ classes against these multiples to obtain the displayed list.

Take the Lang cover of Lemma~\ref{lem-theta-abel-sum} for $a$ based at $W$. For a nontrivial character of the deck group its numerator reduces to $1+S(\zeta^i)T$, where $S(Z)=Z+Z^5+Z^8+Z^{12}$ and $1\le i\le12$. Indeed the four odd entries in the list give the linear coefficient, and the degree-two coefficient is $256$ times a root of unity by the degree-two calculation in the proof of that lemma. Higher coefficients vanish. Since $2$ has order $12$ modulo $13$, the polynomial $\Phi_{13}$ is irreducible over $\F_2$. Neither $S$ nor $1+S$ is divisible by it. Multiplication by $8$ permutes the four exponents, so every $S(\zeta^i)$ is a nonidentity element of $\F_8^\times$ and has exact order seven.

The Prym numerator is the product over these twelve characters, by factorization of the zeta function. On passing to an extension of degree $m$ its reciprocal roots are raised to the $m$th power. Evaluation at $T=1$ gives an even Prym order precisely for $7\mid m$. In particular there is a nonzero rational two-torsion point after degree seven. Its fixed space has dimension divisible by $12$ by Proposition~\ref{prop-theta-constant-twists}, and the Prym dimension is twelve. Thus all geometric two-torsion is rational there, the Prym is ordinary, and its two-torsion is a one-dimensional module over $\F_2[\zeta_{13}]$. Frobenius is a scalar of exact order seven on that module. A nonzero twist multiplies it by a scalar of order thirteen. Their product has exact order ninety-one, as asserted.
\end{proof}

\section{Scope and verification}
Density one concerns a fixed finite support and the rational parameters of a framed family. The uniform bound on fields of definition precedes both limits. In particular the torsion cutoff need not grow together with the field degree. Whether a prime depending on the curve supplies a prescribed nonordinary cyclic cover is a different incidence question. Even a point whose order is divisible by a desired prime can leave the Abel curve when multiplied by its complementary factor. The norm identities above certify actual points on theta. The modular counts in the primitive-root example certify exclusion. On the supersingular pencil the unordered-abscissa calculation leaves only two exceptional conductor candidates over the specified nineteenth extension. On the two-rank-one stratum the equation $ba^{16}=1$ detects the unique exceptional quintic cover among the 156 cyclic covers. The cyclic Prym over the field of 256 elements has geometric two-rank twelve, yet each nonidentity twist has rational two-rank zero until degree ninety-one. Poonen's theorem gives dense odd-order theta points on each finite-field curve, as explained in Section~1; it leaves the prescribed-conductor incidence problem unchanged. The symplectic specialization uses the full joint monodromy at the square level. Finite enumeration on a single fibre cannot establish that monodromy theorem.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the paper in December 2026, building on its own calculations of November 2026 on cyclic covers of genus-two curves; a separate instance of the same model proved the five main theorems again from their statements before reading the proofs and then checked them against the proofs, and the programs were run twice. Claude Opus~5.5 (Anthropic) at effort max read the whole paper and the cited statements of Ozman and Pries and of Pop and Sa\"idi at the source, recomputed the finite claims with its own programs, and wrote the paragraph before Example~\ref{ex-theta-prime-degree-correction} in the wording Rachel Pries suggested. The programs and records are in the \href{\workbenchurl}{workbench}, indexed at \url{\recordurl}. No human has checked this paper, and none of it is formalized. The text and computations are dedicated to the public domain under CC0~1.0.
\end{document}